\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amscd,mathtools}
\usepackage{lmodern,microtype,xcolor}
\definecolor{linkblue}{RGB}{31,64,104}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,bookmarksdepth=3]{hyperref}
\numberwithin{equation}{section}
\newtheorem{principaltheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}\newcommand{\A}{\mathbb A}
\newcommand{\Q}{\mathbb Q}\newcommand{\one}{\mathbf1}
\newcommand{\HZ}{{H\Z}}\newcommand{\HF}{{H\F_p}}
\newcommand{\Spec}{\operatorname{Spec}}\newcommand{\SH}{\mathrm{SH}}
\newcommand{\fib}{\operatorname{fib}}\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\Nis}{\mathrm{Nis}}\newcommand{\Zar}{\mathrm{Zar}}
\newcommand{\HH}{\mathcal H}\newcommand{\Gm}{\mathbb G_m}
\newcommand{\red}{\mathrm{red}}\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\pur}{\operatorname{pur}}\newcommand{\KGL}{\mathrm{KGL}}
\newcommand{\RZ}{\mathrm{RZ}}\newcommand{\Th}{\operatorname{Th}}
\newcommand{\Frac}{\operatorname{Frac}}\newcommand{\susp}{\Sigma}
\DeclareMathOperator{\id}{id}
\newcommand{\wt}{\widetilde}
\newcommand{\MGL}{\mathrm{MGL}}\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\capmap}{\gamma}\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\mot}{\mathrm{mot}}\newcommand{\veff}{\mathrm{veff}}
\newcommand{\Sing}{\mathrm{Sing}}\newcommand{\Corr}{\operatorname{Corr}}
\newcommand{\cd}{\operatorname{cd}}\newcommand{\vcd}{\operatorname{vcd}}

\hypersetup{pdftitle={ABSOLUTE PURITY FOR INTEGRAL MOTIVIC COHOMOLOGY AND THE MOTIVIC SPHERE},
 pdfauthor={Mengzhudong Feng and Haoran Yin},
 pdfsubject={Motivic absolute purity and dyadic specialization},
 pdfkeywords={motivic sphere, absolute purity, integral motivic cohomology, dyadic specialization}}
\title[Absolute purity for motivic cohomology and the sphere]{ABSOLUTE PURITY FOR INTEGRAL MOTIVIC COHOMOLOGY AND THE MOTIVIC SPHERE}
\newcommand{\fenginstitution}{Instanton AI}
\newcommand{\yininstitution}{Department of Mathematics, University of Illinois Urbana-Champaign}
\author[Mengzhudong Feng]{Mengzhudong Feng\textsuperscript{1}}
\address[Mengzhudong Feng]{\fenginstitution}
\email{research@timfeng.com}
\author[Haoran Yin]{Haoran Yin\textsuperscript{2}}
\address[Haoran Yin]{\yininstitution, Urbana, Illinois, USA}
\email{hy42@illinois.edu}
\date{December 9, 2026}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\smallskip
  {\centering\footnotesize
   \textsuperscript{1}\fenginstitution\par
   \textsuperscript{2}\yininstitution\par}}
\makeatother
\begin{document}
\raggedbottom
\begin{abstract}
Assuming strict log resolution, we prove absolute purity for integral motivic
cohomology and for the motivic sphere on every closed immersion between regular
Noetherian schemes. For motivic cohomology we give two proofs of the required
high-degree vanishing, one by coniveau on a resolution and one by deformation
to the normal cone. The slice filtration of algebraic \(K\)-theory then detects the
remaining two degrees in both proofs. For the sphere, the mixed-characteristic
\((0,2)\) case reduces to the \(\eta\)-completion fiber of the mod-\(2\) Moore
spectrum. We prove a rank-one specialization bound independently of resolution.
Together with resolution in characteristic two and descent, this bound makes the completion fiber vanish. The vanishing then gives integral sphere purity.
\end{abstract}
\maketitle

{\small\tableofcontents}

\section{Introduction}\label{sec:intro}
\subsection*{Historical background}

Absolute purity originates in Grothendieck's absolute cohomological
purity conjecture for \'etale cohomology with coefficients invertible
on the base \cite[Exp.~I, \S3.1.4]{SGA5}. The conjecture was proved
by Gabber using Thomason's Atiyah--Hirzebruch spectral sequence for
\'etale \(K\)-theory \cite{Fuj02}. A second proof, also due to
Gabber, was subsequently given using log alterations and a
computation in the semistable case \cite[Exp.~XVI]{ILO14}.

With the development of the six-functor formalism in motivic
homotopy theory, absolute purity was formulated for more general
cohomology theories. Cisinski and D\'eglise established absolute
purity for homotopy algebraic \(K\)-theory \(\KGL\) and rational
motivic cohomology \(H\mathbb Q\) \cite{CD19}.
D\'eglise subsequently conjectured that the motivic sphere
spectrum \(\one\) satisfies absolute purity
\cite[\S1.3, Conj.~B]{Deg}, and proved absolute purity for
rational algebraic cobordism \(\MGL_{\mathbb Q}\).
A general formulation of purity in stable motivic homotopy
theory was given by D\'eglise, Jin, and Khan \cite{DJK},
who constructed fundamental classes and purity transformations
for smoothable lci morphisms.

D\'eglise, Fasel, Jin, and Khan \cite{DFJK} proved absolute
purity for the rational motivic sphere \(\one_{\mathbb Q}\)
using the plus-minus decomposition. They also gave a proof
of absolute purity in equal characteristic based on
Popescu's theorem. Further cases of absolute purity were
established for Hermitian \(K\)-theory \(\mathrm{KQ}\)
\cite{CHN24} and, in the case of closed points of Dedekind
schemes, for the sphere spectrum after inverting the residue
characteristic \cite{RS25}, motivic cohomology \(\HZ\)
\cite{FS}, and the \(\eta\)-inverted sphere
\cite{Rondigs}.

More recently, Jin \cite[Thm.~1.4]{Jin} proved absolute
purity for the motivic sphere spectrum after inverting the
residue characteristics, in arbitrary dimension.
In particular, no additional inversion of \(2\) is required
when the residue characteristic is odd.
His proof uses log alterations, hyperbolic localization,
and the comparison between the \(\eta\)-inverted sphere
and the connective Witt spectrum.
As a consequence, absolute purity away from the residue
characteristics holds for every cellular motivic spectrum,
including \(\MGL\) and \(\HZ\).

The remaining case concerns purity at the residue
characteristic in mixed characteristic.
The construction of integral \(\A^1\)-invariant motivic
cohomology by Bachmann, Elmanto, and Morrow \cite{BEM},
together with its comparison with syntomic cohomology,
provides a means of studying this case.
The integral Hopkins--Morel theorem \cite{BHchar} and
recent results on motivic completion
\cite{BO,BHeta,BEMattis} further relate the purity of
motivic cohomology to that of the sphere spectrum.

In the present paper, we address the remaining
residue-characteristic case under a strict log resolution
hypothesis.

\subsection*{The purity theorems}
We work in the integral Nisnevich stable motivic homotopy category \(\SH(-)\).
Let \(i:Z\hookrightarrow X\) be a closed immersion between regular Noetherian
schemes, and write \(N_i=N_{Z/X}\) for its normal bundle. For an absolute
motivic spectrum \(E\), the fundamental class of \(i\) defines a map
\begin{equation}\label{eq:intro-purity}
  \pur_i(E_X):\Th_Z(-N_i)\otimes E_Z \longrightarrow i^!E_X
\end{equation}
in \(\SH(Z)\). Absolute purity for \(E\) means that this map is an equivalence
for every such pair. The geometric hypothesis we use is the following.

\begin{hypothesis}[Strict log resolution]\label{hyp:res}
Let \(P\) be an integral, excellent Noetherian scheme. Let \(B\subset P\) be
nowhere dense and closed, containing the singular locus of \(P\). Suppose that
the positive-characteristic residue fields at points of \(B\) are \(F\)-finite.
There exists a projective birational morphism \(Y\to P\), an isomorphism off
\(B\), such that \(Y\) is regular and the reduced inverse image of \(B\) is a
strict normal-crossings divisor.
\end{hypothesis}
A field of characteristic \(p>0\) is \(F\)-finite if it is finite over its
subfield of \(p\)-th powers. For the pairs used below, Hypothesis~\ref{hyp:res}
is the existence statement in the Resolution Lean project overview
\cite[Def.~2.1.4 and Thm.~A]{Res}.

\begin{principaltheorem}[Integral motivic cohomology]\label{thm:oriented}
Assume Hypothesis~\ref{hyp:res}. For every closed immersion \(i:Z\hookrightarrow X\)
between regular Noetherian schemes, the map \(\pur_i(\HZ_X)\) is an equivalence.
On a component of codimension \(c\), the orientation identifies it with
\[
               \HZ_Z(-c)[-2c]\longrightarrow i^!\HZ_X .
\]
\end{principaltheorem}

\begin{principaltheorem}[The integral motivic sphere]\label{thm:sphere}
Under Hypothesis~\ref{hyp:res}, for every closed immersion \(i:Z\hookrightarrow X\)
between regular Noetherian schemes, the fundamental class induces an equivalence
\[
              \pur_i(\one_X):\Th_Z(-N_i)\xrightarrow{\ \simeq\ }i^!\one_X .
\]
\end{principaltheorem}
Both theorems allow arbitrary Krull dimension for \(X\). The tensor formula
for the fundamental class then gives absolute purity for every cellular
absolute motivic spectrum.

\subsection*{The two proofs of Theorem~\ref{thm:oriented}}
The essential calculation is local at the residue prime \(p\). Let \(w\) be
the closed point of a regular local scheme \(W\), flat and essentially of
finite type over \(\Z_{(p)}\), with \(\operatorname{char}\kappa(w)=p\).
Section~\ref{sec:support} reduces purity for \(H\F_p\) to a calculation of
the Gysin map at \(w\) and at the auxiliary local schemes of
Lemma~\ref{lem:field}. In degree \(a\) and weight \(j\), the cohomology of
its cofiber is the kernel of a cap product on cohomology with support
at \(w\), as in \eqref{eq:capker}. Lemma~\ref{lem:lower} gives the
vanishing of this kernel for \(a\le j\).

We give two geometric arguments for the upper range \(a>j+2\).
In Section~\ref{sec:oriented} we pull a class in the kernel to a resolution
of a blowup of \(W\). The reduced fiber over \(w\) is a strict normal-crossings
divisor. Its coniveau filtration and the induction hypothesis in lower
dimensions show that the pullback vanishes. The trace along the resolution
and blowup then gives vanishing on \(W\).
In Appendix~\ref{app:second} we instead represent a supported class on a
single modification and bound the cohomology to which it pulls back on a
resolution. Deformation to the normal cone shows that a nonzero cofiber
class would persist in higher dimension, raising its degree by one at each
step and preserving its weight. After sufficiently many steps its degree
exceeds the bound.

Either argument leaves just the two values \(a-j=1,2\). The slices of
\(\KGL/p\) are Tate twists of \(H\F_p\), and every differential in the
resulting spectral sequence \eqref{eq:tower} increases \(a-j\) by at least
two. Thus both rows survive to the abutment, which is zero by absolute
purity for algebraic \(K\)-theory. This proves purity modulo \(p\).
Combining it with purity after inverting \(p\) gives integral purity on
the arithmetic models. Lemma~\ref{lem:approx} extends it to all regular
Noetherian pairs.

\subsection*{Dyadic specialization and the proof of Theorem~\ref{thm:sphere}}
To pass from motivic cohomology to the sphere, let \(C_i\) be the cofiber
of \(\pur_i(\one_X)\). Theorem~\ref{thm:oriented} first gives purity for
\(\MGL\) and then for \(\one/\eta\), where \(\eta:G\to\one\) is the stable
Hopf map and \(G=(\Gm,1)=S^{1,1}\). In Section~\ref{sec:sphere} we deduce
that \(\eta\) acts invertibly on \(C_i\) and that \(C_i[1/2]=0\).
At an odd residue prime \(p\), Jin's theorem also gives \(C_i[1/p]=0\),
so \(C_i=0\) on the corresponding mixed-characteristic local pairs.
It remains to show \(C_i/2=0\) in mixed characteristic \((0,2)\).

Write \(M_T=\one_T/2\) for the mod-\(2\) Moore spectrum over \(T\).
The action of \(\eta\) on the cofiber identifies \(C_i/2\) with the cofiber
of the map
\[
   \Th_Z(-N_i)\otimes V_Z \longrightarrow i^!V_X,\qquad
   V_T=\lim_{n\ge1}G^nM_T ,
\]
by \eqref{eq:vt}. Here \(G^n\) denotes the \(n\)-fold smash power and the
transition maps are induced by \(\eta\). Thus sphere purity on a dyadic
model follows once the tower vanishes on \(X\) and on \(Z\). To control
its finite stages, we study specialization from the fraction field of a
rank-one valuation ring to its residue field.

\begin{principaltheorem}[Rank-one dyadic specialization]\label{thm:link}
Let \(A\) be a rank-one valuation ring of mixed characteristic \((0,2)\), with
fraction field \(K\), residue field \(k\), and \(C=\cd_2 K<\infty\). Write
\(j:\Spec K\hookrightarrow\Spec A\) and \(i:\Spec k\hookrightarrow\Spec A\)
for the generic and closed immersions. Then
\begin{equation}\label{eq:main}
  [S^{s,0},G^N i^*j_*M_K]=0
  \qquad
  \begin{cases}
       N>C+s &\text{if }s\ge 0,\\
       N\ge 0 &\text{if }s<0 .
  \end{cases}
\end{equation}
\end{principaltheorem}
Here the brackets denote morphisms in \(\SH(k)\). The estimate holds for
every rank-one value group and is independent of Hypothesis~\ref{hyp:res}.
In Section~\ref{sec:dyadic-specialization} we first prove an estimate on
smooth affine schemes over \(K\). Its weight threshold increases by one
when the dimension increases by one. This is precisely the increase in
weight available at each \(\Gm\)-stabilization, so the estimate persists
after stabilization.

Section~\ref{sec:dyadic-tower} uses the characteristic-two case of
Hypothesis~\ref{hyp:res}, together with Theorem~\ref{thm:link} and descent,
to prove \(V_T=0\) for every separated finite-type \(\Z_{(2)}\)-scheme
\(T\). Applying this to both \(X\) and \(Z\) gives \(C_i/2=0\), so
multiplication by \(2\) on \(C_i\) is an equivalence. Since \(C_i[1/2]=0\),
we obtain \(C_i=0\). Passing the canonical purity map from these models
to regular local pairs completes the proof of Theorem~\ref{thm:sphere}.

\section{Purity with support and the closed-point criterion}\label{sec:support}
\subsection{Coefficients, supports and structural fundamental classes}
Write \(G(j)[a]=\Sigma^{a,j}G\) for the twist of \(G\) of cohomological degree \(a\) and
weight \(j\). A morphism \(f\) is \emph{smoothable lci} if it factors as a regular closed
immersion followed by a smooth morphism (lci stands for local complete intersection). For
such \(f\), write \(T_f\) for its virtual tangent bundle, a class in \(K\)-theory, and
\(\Th(T_f)\) for the associated Thom spectrum. The fundamental class of \(f\) gives a purity
transformation \(\Th(T_f)\otimes f^*G\to f^!G\), which for a regular closed immersion is the
purity map. We use its compatibility with composition and with transverse
base change \cite[\S\S3.2--3.3, 4.3]{DJK}.

\begin{definition}[The cofiber of the purity map and cohomology with support]
Following \cite[\S2.5]{Jin}, write \(i^\triangle G=\cofib(\pur_i(G))\) for the cofiber of the
purity map, so that \(G\) is pure for \(i\) when \(i^\triangle G=0\).
For \(G\in\SH(T)\) let \(\Gamma(T,G)=\Map_{\SH(T)}(\one_T,G)\). If \(E\subset T\) is closed and \(V=T\setminus E\), let
\[
 H^{a,j}_E(T;G)=\pi_0\fib\bigl(\Gamma(T,G(j)[a])\to\Gamma(V,G|_V(j)[a])\bigr).
\]
For \(\Lambda=\Z,\F_p\) write \(\Lambda(j)\) for the \(\A^1\)-invariant motivic
complex of weight \(j\) on the Nisnevich site. With \(H\Lambda_T\) as coefficient,
this is the usual cohomology with support
\[
 \begin{aligned}
  R\Gamma_E(T,\Lambda(j))&=\fib\bigl(R\Gamma(T,\Lambda(j))\to R\Gamma(V,\Lambda(j))\bigr),\\
  H^{a,j}_E(T;\Lambda)&=H^a\bigl(R\Gamma_E(T,\Lambda(j))\bigr).
 \end{aligned}
\]
\end{definition}
For fixed \(i\), the functor \(i^\triangle\) is exact and preserves colimits. This is clear
for the source of the purity map. For \(i^!\), note that restriction to the open complement
of \(Z\), which is quasi-compact, preserves compact generators. Its right adjoint therefore
preserves colimits, and the localization triangle shows that \(i^!\) does as well. If
\(L\in\SH(X)\) is invertible, the projection formula identifies
\[
 i^!G\otimes i^*L\xrightarrow{\ \sim\ }i^!(G\otimes L),\qquad
 i^\triangle(G\otimes L)\simeq (i^\triangle G)\otimes i^*L .
\]
Both sides preserve colimits in \(L\), so these formulas extend to all \emph{cellular}
\(L\), that is, to all objects of the localizing subcategory generated by the bigraded
spheres \cite[Lem.~2.11]{Jin}. We refer to them as the tensor formula.

Fix a prime \(p\) and put \(S=\Spec\Z_{(p)}\). For the closed-point criterion and its
applications in Section~\ref{sec:oriented} and Appendix~\ref{app:second}, write
\(H=H\F_p\) and \(H_T=\HZ_T/p\) for its pullback to an \(S\)-scheme \(T\). Here \(\HZ\)
is Spitzweck's motivic cohomology spectrum. Over \(\Spec\Z\) it agrees with the zeroth slice
\(s_0\KGL_{\Z}\) of algebraic \(K\)-theory, and \(s_0\KGL\) is compatible with pullback.
Together these facts identify the sections of \(H_T(j)\) with the motivic complex
\(R\Gamma(T,\F_p(j))\) \cite[Rem.~4.14, Thm.~9.3 and Cor.~9.4--9.7]{BEM}. The identification
is natural in \(T\), in particular for restriction to open subschemes, so it is compatible
with cohomology with support.

Schemes essentially of finite type over \(S\) are treated as localizations of
quasi-projective \(S\)-schemes, which we call their \emph{models}. If a model \(Y\) is
regular, its structure map \(q:Y\to S\) is smoothable lci, because a closed immersion of a
regular scheme into projective or affine space over \(S\) is a regular immersion. For a
localization, the fundamental class of the structure map and its virtual relative dimension
are defined on a finite-type model and then restricted. Finally, if \(U\subset W\) is open,
a \emph{\(U\)-admissible blowup} of \(W\) is the blowup of a coherent ideal whose
restriction to \(U\) is the unit ideal. Such a blowup is canonically an isomorphism over
\(U\).

\begin{definition}[Cap product with the structural fundamental class]\label{def:cap}
Let \(q:Y\to S\) be smoothable lci of virtual relative dimension \(n\). The orientation of
\(H\F_p\) identifies the Thom twist \(\Th(T_q)\otimes H_Y\) with \(H_Y(n)[2n]\), so the
purity transformation of \(q\) becomes a map \(H_Y(n)[2n]\to q^!H_S\). Removing the twist,
write
\[
 \omega_{Y/S}=(q^!H_S)(-n)[-2n],\qquad \capmap_Y:H_Y\longrightarrow\omega_{Y/S}.
\]
We call \(\capmap_Y\) the \emph{structural fundamental class} of \(Y\). We use the same
symbol for the map it induces on cohomology with support,
\(H^{a,j}_E(Y;\F_p)\to H^{a,j}_E(Y;\omega_{Y/S})\), and call this map the \emph{cap product}
with the structural fundamental class.
\end{definition}

\subsection{The Gysin map at a closed point and the \texorpdfstring{\(K\)}{K}-theory filtration}\label{sec:criterion}
Let \(W=\Spec R\) be regular local, flat and essentially of finite type over \(S\).
Write \(i_w:w=\Spec k\hookrightarrow W\) for its closed point, where \(k\) has characteristic \(p\).
Put \(U=W-\{w\}\) and \(d=\dim W\). For \(G\in\SH(k)\) write
\(G^{a,j}(k)=[\one_k,G(j)[a]]\) for the group of homotopy classes of maps, and \(G_L\) for
the pullback of \(G\) to a field extension \(L/k\).

\begin{lemma}[Detecting nonzero objects on finitely generated fields]\label{lem:field}
If \(G\in\SH(k)\) is nonzero, there are a finitely generated separably generated extension
\(L/k\) and integers \(a,j\) with \(G_L^{a,j}(L)\ne0\). Every such extension lifts to an
essentially smooth flat local map \(R\to R'\) with residue field extension \(L/k\),
\(\mathfrak m_RR'=\mathfrak m_{R'}\), and \(\dim R'=d\).
Writing \(i_L:\Spec L\hookrightarrow\Spec R'\) for the closed point, the pullback of
\(i_w^\triangle(H_W)\) to \(L\) is identified with \(i_L^\triangle(H_{R'})\).
\end{lemma}
\begin{proof}
For the first assertion, suppose that \(G_L^{a,j}(L)=0\) for all such \(L\) and all
\(a,j\). We show \(G=0\). For each \(a,j\) consider the presheaf
\(X\mapsto\Omega^\infty\Gamma(X,G(j)[a])\) on smooth \(k\)-schemes. It is \emph{finitary},
that is, it takes cofiltered limits of schemes with affine transition maps to filtered
colimits, because \(\SH\) is continuous. It satisfies Nisnevich descent, and it is
deflatable in the sense of \cite{BK} because it is \(\A^1\)-invariant. The Gersten theorem
for finitary deflatable Nisnevich sheaves \cite[Ex.~3.4 and Prop.~3.6]{BK} therefore
applies: for the henselization of a local ring of a smooth \(k\)-scheme, the homotopy groups
of the sections inject into those of the fraction field. This fraction field is the filtered
union of the fraction fields of integral pointed \'etale neighborhoods, each of which is
finitely generated and separably generated over \(k\). By continuity and our assumption,
every homotopy sheaf of these presheaves vanishes at every henselian stalk. The small
Nisnevich site of a smooth \(k\)-scheme of finite type has finite homotopy dimension and is
hypercomplete \cite[Thm.~3.18 and Cor.~3.27]{CM}, so the vanishing of all homotopy sheaves
implies that the sections over every smooth \(k\)-scheme vanish. Since the shifted and
twisted suspension spectra of smooth \(k\)-schemes generate \(\SH(k)\), it follows that
\(G=0\).

For the lift, choose a smooth integral \(k\)-scheme with function field \(L\) and shrink it
until it has a standard \'etale presentation over an affine space over \(k\). Lift this
presentation to \(R\), invert the Jacobian so that the lift is \'etale over affine space
over \(R\), and let \(R'\) be the local ring of the lifted scheme at the generic point of
its special fiber, whose residue field is \(L\). Then \(R'\) is flat over \(R\) with closed
fiber \(\Spec L\), so a regular system of parameters of \(R\) is a regular sequence
generating the maximal ideal of \(R'\). In particular \(R'\) is regular of dimension \(d\).

It remains to compare the two purity maps. Before localizing, smooth base change identifies
the fundamental classes. To pass to the local ring, write the generic point as the inverse
limit of its open neighborhoods. Continuity of \(\SH\) on compact objects identifies the
Thom twists, and the localization triangle together with continuity on the quasi-compact
open complements identifies the extraordinary pullbacks. Flatness ensures that the squares
involved are transverse, so the purity maps correspond
\cite[A.12--13, Prop.~B.19 and proof of Lem.~C.4]{DFJK}.
\end{proof}

Since \(k\) has characteristic \(p\), one has
\(R\Gamma(k,\F_p(c))\simeq (K_c^{\mathrm M}(k)/p)[-c]\)
for \(c\ge0\), where \(K^{\mathrm M}\) is Milnor \(K\)-theory, and
\(R\Gamma(k,\F_p(c))=0\) for \(c<0\) \cite[Cor.~7.19 and 9.4]{BEM}.
Take sections over \(k\) of the purity map \(\pur_{i_w}(H_W)\) and trivialize its Thom twist
by the orientation. This gives the \emph{Gysin map} \((i_w)_*\) and its cofiber,
\begin{equation}\label{eq:defect}
 \begin{aligned}
 C_{w/W}(j)&=\cofib\!\left(R\Gamma(k,\F_p(j-d))[-2d]
               \xrightarrow{\ (i_w)_*\ }R\Gamma_w(W,\F_p(j))\right),\\
 H^a(C_{w/W}(j))&=\big(i_w^\triangle H_W\big)^{a,j}(k).
 \end{aligned}
\end{equation}
By Lemma~\ref{lem:field}, purity of \(H\) at \(w\) amounts to the vanishing of these groups
for \(W\) and for each \(\Spec R'\).

The cap product \(\capmap_W\) of Definition~\ref{def:cap} is a left inverse to
\((i_w)_*\). To see this, choose a finite-type model of \(W\) and a smooth dense open
subscheme \(Q\) of the closure of \(w\) in its special fiber, which exists because \(\F_p\)
is perfect. The structure map \(Q\to S\) factors as a smooth map to \(\Spec\F_p\) followed
by the inclusion of the closed point of \(S\). It is pure for \(H\), by smooth purity and
the purity of \(\HZ\) at the closed point of \(\Spec\Z_{(p)}\)
\cite[Prop.~8.3 and Cor.~8.4]{FS}. Since fundamental classes are compatible with
composition, the fundamental class of \(Q\to S\) is the composite of the Gysin map of \(Q\)
in the model with the cap product of the model. If \(r=\trdeg_{\F_p}k\), the virtual
relative dimensions over \(S\) of the model and of \(Q\) are \(d-1+r\) and \(r-1\). Their
difference \(d\) accounts for the shift by \(2d\) and the twist by \(d\) in
\eqref{eq:defect}. After localizing at \(w\), the composite \(\capmap_W\circ(i_w)_*\) is
therefore the identity of \(H^{a-2d,j-d}(k;\F_p)\). So \((i_w)_*\) is split injective on
cohomology in every degree, and the long exact sequence of the cofiber, in degrees \(a\)
and \(a+1\), gives
\begin{equation}\label{eq:capker}
 H^a(C_{w/W}(j))\simeq
 \ker\!\left(H^{a,j}_w(W;\F_p)\xrightarrow{\ \capmap_W\ }H^{a-2d,j-d}(k;\F_p)\right).
\end{equation}

\begin{lemma}[Lower bound]\label{lem:lower}
For \(j\ge0\), \(H^{a,j}_w(W;\F_p)=0\) if \(a\le j\). For \(j<0\) it vanishes in all degrees.
\end{lemma}
\begin{proof}
Let \(j\ge0\). For \(T\) regular and flat over \(S\), compare motivic cohomology with the
\'etale cohomology of the generic fiber by forming
\[
 L_j(T)=\cofib\big(R\Gamma(T,\F_p(j))\longrightarrow R\Gamma_{\et}(T[1/p],\mu_p^{\otimes j})\big).
\]
Chen's theorem \cite[Thm.~3.6]{Chen} supplies the condition
\(\mathrm{Val}(S,p,j)\) of \cite[\S8.1]{BEM}. Consequently,
\cite[Lem.~8.11 and (8.12)]{BEM} shows that \(L_j(T)\in D^{\ge j-1}\) and that
\(H^{j-1}(L_j(T))\) injects into the product, over the points \(x\) of the special fiber,
of the groups \(\Omega^j_{\kappa(x),\log}\) of logarithmic differential forms. We show that
every component of this injection is zero. Fix \(x\) and blow up the maximal ideal of
\(\mathcal O_{T,x}\). The exceptional divisor is a projective space over \(\kappa(x)\), and
the henselization of the local ring of the blowup at its generic point is a discrete
valuation ring \(V\) whose residue field is a purely transcendental extension of
\(\kappa(x)\). (If \(\mathcal O_{T,x}\) has dimension one, it is already a discrete
valuation ring and no blowup is needed.) Write \(\kappa(V)\) for the residue field of
\(V\), and compose the \(x\)-component \(H^{j-1}(L_j(T))\to\Omega^j_{\kappa(x),\log}\)
with the restriction map \(\Omega^j_{\kappa(x),\log}\to\Omega^j_{\kappa(V),\log}\). By
naturality, this composite factors through \(H^{j-1}L_j(V)\), which is zero by the
computation for valuation rings in \cite[proof of Lem.~8.11(1)]{BEM}. So the composite is
zero. Since \(\kappa(V)\) is purely transcendental over \(\kappa(x)\), the restriction map
on logarithmic forms is injective, and therefore the \(x\)-component itself is zero.
Hence \(L_j(T)\in D^{\ge j}\).

Apply this to \(W\) and to \(U\). They have the same generic fiber, so the \'etale terms
agree and the fiber of \(L_j(W)\to L_j(U)\) is \(R\Gamma_w(W,\F_p(j))[1]\). This fiber lies
in \(D^{\ge j}\), which gives the vanishing for \(a\le j\). For \(j<0\) the complexes
\(R\Gamma(W,\F_p(j))\) and \(R\Gamma(U,\F_p(j))\) are both zero.
\end{proof}
A second proof of the lower bound for \(j\ge0\), by restriction to a discrete valuation
ring through \(w\), is given in Lemma~\ref{lem:low}.

\begin{proposition}[The slice spectral sequence of algebraic \(K\)-theory]\label{prop:criterion}
Suppose that the kernel in \eqref{eq:capker} vanishes for \(j\ge0\) and \(a>j+2\)
on \(W\) and on each \(\Spec R'\) of Lemma~\ref{lem:field}. Then \(i_w^\triangle H_W=0\).
\end{proposition}
\begin{proof}
The idea is to filter algebraic \(K\)-theory, which is known to be pure, by its slice
filtration, whose graded pieces are twists of \(\HZ\). Let \(f_j\KGL\to\KGL\) be the
\(j\)-effective cover and \(s_j\KGL=\cofib(f_{j+1}\KGL\to f_j\KGL)\) the \(j\)-th slice.
Write \(B^j=\Gamma\big(k,i_w^\triangle((f_j\KGL_W)/p)\big)\) for the sections over \(k\) of
the cofiber of the purity map of \((f_j\KGL_W)/p\).
Bott periodicity gives \(f_j\KGL_T=\mathrm{kgl}_T(j)[2j]\), where
\(\mathrm{kgl}=f_0\KGL\). The compatibility of \(\mathrm{kgl}\) with pullback and the
identification of \(s_0\KGL\) give \(s_j\KGL_T\simeq\HZ_T(j)[2j]\)
\cite[Thm.~9.3, Cor.~9.6(1) and 9.7]{BEM}.
For \(T=W,U,\Spec k\), \(\Gamma(T,f_j\KGL_T)\) is the \(j\)-th term of the filtration on
homotopy \(K\)-theory \(\mathrm{KH}(T)\) constructed in \cite[\S4.2 and Cor.~9.5]{BEM}.
Since \(i_w^\triangle\) is exact and the purity map is natural in the coefficient,
\(\cofib(B^{j+1}\to B^j)\simeq C_{w/W}(j)[2j]\). The tower
\(\cdots\to B^{j+1}\to B^j\to\cdots\) therefore gives a spectral sequence
\begin{equation}\label{eq:tower}
 E_1^{j,n}=H^{2j-n}(C_{w/W}(j)),\qquad
 d_s:E_s^{j,n}\longrightarrow E_s^{j+s,n-1}\quad(s\ge1).
\end{equation}
We check that it converges to zero. In one direction,
\(\colim_{j\to-\infty}f_j\KGL\simeq\KGL\). The unit is compact, \(i_w^!\) preserves
colimits, and \(\KGL\) is pure \cite[Ex.~4.3.13]{DJK}, so \(\colim_{j\to-\infty}B^j=0\).
The graded pieces \(C_{w/W}(j)\) vanish for \(j<0\), so the tower is constant in negative
degrees and \(B^0=0\). In the other direction, the weight-\(j\) term of the filtration on
the homotopy \(K\)-theory of a scheme of valuative dimension \(e\) is \((j-e)\)-connective
\cite[Cor.~9.5]{BEM}. For \(W\) and \(U\) one has \(e\le d\) and \(e\le d-1\) respectively,
so the fiber of the restriction from \(W\) to \(U\) is \((j-d)\)-connective. After
trivializing the normal space of \(w\) in \(W\), the source of the purity map is the
weight-\((j-d)\) term on \(k\), which satisfies the same bound. These bounds are preserved
by reduction modulo \(p\) and by passing to the cofiber.

To use this, fix \(j,n\) and \(J>\max(j,n+d+1)\), and put
\(Q_J^s=\cofib(B^J\to B^s)\) for \(0\le s\le J\). This is a finite filtration of
\(Q_J^0\): one has \(Q_J^J=0\), and the graded pieces
\(\cofib(Q_J^{s+1}\to Q_J^s)\simeq\cofib(B^{s+1}\to B^s)\simeq C_{w/W}(s)[2s]\), for
\(0\le s<J\), are the ones computed above. Its spectral sequence consists of the columns
\(0\le s<J\) of \eqref{eq:tower} and converges to the homotopy groups of \(Q_J^0\). Since
\(B^0=0\), we have \(Q_J^0\simeq B^J[1]\), and the connectivity bound gives
\(\pi_n(Q_J^0)=0\).

Now put \(a=2j-n\). By Lemma~\ref{lem:lower}, \eqref{eq:capker} and the hypothesis,
\(E_1^{j,n}\) can be nonzero only if \(a-j\in\{1,2\}\). A differential \(d_s\) increases
\(a-j\) by \(s+1\ge2\), so it cannot connect two such groups. All differentials of the
spectral sequence of the finite filtration \(Q_J^\bullet\) therefore vanish, so
\(E_1^{j,n}=E_\infty^{j,n}\) is a subquotient of \(\pi_n(Q_J^0)=0\). Hence each
\(E_1^{j,n}\) vanishes. The same argument applies to each \(\Spec R'\) of Lemma~\ref{lem:field}, and so
gives the corresponding vanishing over each field \(L\). That lemma then gives
\(i_w^\triangle H_W=0\) in \(\SH(k)\).
\end{proof}

\section{Integral motivic cohomology on regular pairs}\label{sec:oriented}
The proof of Theorem~\ref{thm:oriented} uses the following comparison on quasi-compact, quasi-separated
\(\Z_{(p)}\)-schemes.
\begin{equation}\label{eq:syntomic}
 \F_p(j)\simeq \Z(j)^{\mathrm{cdh}}/p
       \simeq L_{\mathrm{cdh}}\tau_{\le j}^{\mathrm{obj}}\F_p(j)^{\mathrm{syn}}
       \qquad(j\ge0).
\end{equation}
Here \(\Z(j)^{\mathrm{cdh}}\) is the cdh-local motivic complex of \cite{BEM},
\(\F_p(j)^{\mathrm{syn}}\) is mod-\(p\) syntomic cohomology,
\(\tau^{\mathrm{obj}}_{\le j}\) is the truncation of this presheaf ring by ring, and
\(L_{\mathrm{cdh}}\) is cdh sheafification. Indeed, \cite[Thm.~3.6]{Chen} establishes the
condition \(\mathrm{Val}(\Z,p,j)\) of \cite[\S8.1]{BEM} for every prime \(p\) and every
\(j\ge0\). The first identification is then \cite[Cor.~9.4]{BEM} over \(\Spec\Z\), which
has finite valuative dimension, reduced modulo \(p\). The second is
\cite[Thm.~7.16 and Lem.~5.44(2)]{BEM}; the Nisnevich sheafification of the truncated
syntomic presheaf that appears there is absorbed by the subsequent cdh sheafification.
No Noetherian hypothesis is involved, so \eqref{eq:syntomic} applies to non-Noetherian
valuation rings and to their fraction fields. Both identifications are functorial in the
ring.

In particular \(\F_p(j)\) is a cdh sheaf and it is finitary, that is, it commutes with
filtered colimits of rings. It also satisfies \emph{Milnor excision}
\cite[Thm.~7.21]{BEM}, \cite[Cor.~3.7]{Chen}: for rings \(A_1,A_2,C\) with maps
\(A_i\to C\), at least one of which is surjective, the complex of \(A_1\times_C A_2\) is
the homotopy pullback of the complexes of \(A_1\), \(A_2\) and \(C\). This is proved for
the integral complexes \(\Z(j)\), and reduction modulo \(p\) is exact, so it holds for
\(\F_p(j)\) on arbitrary rings.

\subsection{Vanishing on a modification}\label{sec:mod}
We keep the notation of Subsection~\ref{sec:criterion}. For a finitely presented \(W\)-scheme
\(P\) write \(P_U=P\times_WU\) and \(P_w=P\times_Ww\), and set
\(R\Gamma_{P_w}(P,\F_p(j))=\fib(R\Gamma(P,\F_p(j))\to R\Gamma(P_U,\F_p(j)))\).
A morphism of \(W\)-schemes induces pullback maps on both terms and hence on the fiber. We
call the resulting map the pullback on cohomology with support.

\begin{proposition}\label{prop:cover}
Let \(j\ge0\) and \(a>j+1\). For every \(x\in H^{a,j}_w(W;\F_p)\) there are a projective
\(U\)-admissible blowup \(g:P\to W\) and a finite Nisnevich cover \(\{P_\nu\to P\}\) such
that the pullback of \(x\) to \(H^{a,j}_{(P_\nu)_w}(P_\nu;\F_p)\) vanishes for every
\(\nu\).
\end{proposition}
\begin{proof}
We work on the relative Riemann--Zariski space \(\mathfrak X=\RZ_U(W)\), the inverse limit
of the proper modifications of \(W\) that are isomorphisms over \(U\). The
\(U\)-admissible blowups are cofinal among these modifications \cite[Tag 081T]{Stacks}. We
only use blowups that dominate the blowup of \(w\), so that the ideal of the closed fiber
is invertible. By Temkin's description, the local ring of \(\mathfrak X\) at a point over
\(w\) is a fiber product \(A\times_F V\), where \(A=\mathcal O_{U,u}\) is the local ring of
a point \(u\in U\), \(F=\kappa(u)\) is its residue field, and \(V\) is a valuation ring of
\(F\) \cite[3.1.7(ii), Cor.~3.5.2]{Temkin}. Let \(t\) be a local generator of the ideal of
the closed fiber at this point. Since \(U\times_W\Spec V=\Spec V[1/t]\), the minimality
built into Temkin's description makes \(\Spec F\) a closed subscheme of \(\Spec V[1/t]\).
It also contains the generic point, so \(V[1/t]=F\). Consequently, inverting \(t\) in
\(A\times_F V\) gives \(A\).

Write \(D\) for the henselization of \(A\times_F V\). Henselization is flat and commutes
with passing to the quotient \(V\), so \(D\) sits in a Milnor square (a cartesian square
of rings in which one of the maps to the common target is surjective) with vertices
\(D,D[1/t],V^h,V^h[1/t]\). Henselization does not change the value group, so
\(V^h[1/t]=\Frac V^h\) \cite[Tag 0ASK]{Stacks}. Motivic cohomology takes Milnor squares to
cartesian squares; this is Milnor excision \cite[Thm.~7.21]{BEM}, \cite{EHIKmilnor}. Hence the
complex of \(\Spec D\) with support in \(V(t)\) is
\(\fib(R\Gamma(V^h,\F_p(j))\to R\Gamma(\Frac V^h,\F_p(j)))\).
At a henselian valuation ring and at its fraction field, the comparison
\eqref{eq:syntomic} identifies \(\F_p(j)\) with the truncation in degrees \(\le j\) of
syntomic cohomology \cite[Thm.~3.6 and Cor.~3.7]{Chen},
\cite[Lem.~5.44(2), Thm.~7.16 and Cor.~9.4]{BEM}. Thus both terms lie in \(D^{\le j}\).
The long exact cohomology sequence gives \(H^{a,j}_{V(t)}(\Spec D;\F_p)=0\)
for \(a>j+1\).

We now descend this vanishing to a single blowup. A point of \(\mathfrak X\) has a
\emph{center} on each blowup \(P\), namely its image. The ring \(D\) is the filtered
colimit of the coordinate rings of pointed \'etale neighborhoods of these centers, taken
over all blowups: the local rings of \(\mathfrak X\) and their residue fields are the
filtered colimits of those at the centers, and a standard \'etale neighborhood together
with its lift of the residue field descends to a finite stage. Because \(\F_p(j)\) commutes
with filtered colimits of rings, for these rings and also after inverting \(t\), the image
of \(x\) already vanishes on one such \'etale neighborhood \(N\to P\) of the center. The
lift of the residue field of the center to \(N\) extends to a section of \(N\to P\) over a
dense open subset of the reduced closure of the center. The preimages in \(\mathfrak X\)
of the locally closed subsets obtained in this way, together with \(U\), cover
\(\mathfrak X\). They are constructible, and \(\mathfrak X\) is compact in the
constructible topology, so finitely many of them suffice. Take a single blowup \(P\)
dominating the finitely many blowups involved. Every point of \(P\) is the center of a
point of \(\mathfrak X\): choose a valuation ring of the function field that dominates its
local ring, and take its centers on the blowups dominating \(P\). Therefore the pullbacks
to \(P\) of the selected \'etale maps, together with \(U\), form a Nisnevich cover of \(P\)
with the required property.

\end{proof}

\begin{lemma}[A left inverse to pullback along a modification]\label{lem:trace}
Let \(h:Y\to W\) be a projective birational morphism of regular integral Noetherian
schemes, let \(B\subset W\) be closed and \(F=Y\times_W B\). For \(\Lambda=\Z,\F_p\), the
pullback \(H^{a,j}_B(W;\Lambda)\to H^{a,j}_F(Y;\Lambda)\) admits a left inverse.
\end{lemma}
\begin{proof}
Since \(Y\) and \(W\) are regular, a closed embedding of \(Y\) in a projective space over
\(W\) exhibits \(h\) as smoothable lci of virtual relative dimension zero. Write
\(R_T=H\Lambda_T\). The fundamental class of \(h\), with its Thom twist trivialized by the
orientation, is a map \(R_Y\to h^!R_W\). Composing with the counit of the adjunction gives
an \(R_W\)-linear \emph{trace} \(h_*R_Y\to h_*h^!R_W\to R_W\).
The composite of the unit \(R_W\to h_*R_Y\) with the trace is multiplication by an element
of \(H^{0,0}(W;\Lambda)\). This group consists of the locally constant \(\Lambda\)-valued
functions on \(W\) \cite[Cor.~9.12]{BEM}, so restriction to the generic point of the
integral scheme \(W\) is injective on it. Over the dense open subset where \(h\) is an
isomorphism the composite is the identity, so the element is \(1\). Now let
\(i_B:B\hookrightarrow W\) be the inclusion and apply \(\Map_{\SH(W)}(i_{B*}\one_B,-)\),
with the appropriate twist and shift, to the unit and to the trace. By proper base change
for \(i_B\) and adjunction, the unit induces the pullback on cohomology with support. The
trace therefore induces a left inverse to it \cite[\S\S2.3, 3.3, 4.3]{DJK}.
\end{proof}

\subsection{Cohomology with support on a resolution}\label{sec:coniveau}
\begin{lemma}[Local concentration]\label{lem:concentration}
Let \(T\) be regular local, flat and essentially of finite type over \(S\).
If \(E\subset T\) is a strict normal-crossings divisor contained in the special fiber, then
\(H^{a,j}_E(T;\omega_{T/S})=0\) for \(a\ne j+1\).
\end{lemma}
\begin{proof}
Write \(E=\bigcup_i D_i\), where the \(D_i\) are cut out by distinct members of a regular
system of parameters of \(T\). Let \(D_I\) be the intersection of \(s\ge1\) of the
components. It is regular local of codimension \(s\) in \(T\) and essentially smooth over
\(\F_p\). The extraordinary pullback of \(\omega_{T/S}\) to \(D_I\) is, up to twist, the
extraordinary pullback of \(H_S\) along the structure map \(D_I\to S\). It can therefore
be computed on a smooth model of \(D_I\) over \(\F_p\) and then localized, and it does not
depend on the embedding of \(D_I\) in \(T\). Smooth purity and purity of
\(\Spec\F_p\hookrightarrow S\) give, since the virtual relative dimensions of \(T\) and
\(D_I\) over \(S\) differ by \(s\),
\[
                  H^{v,j}_{D_I}(T;\omega_{T/S})\simeq H^{v-2s,j-s}(D_I;\F_p).
\]
If \(j-s\ge0\), the mod-\(p\) motivic complex of weight \(j-s\) on \(D_I\) is the sheaf of
logarithmic differential forms, placed in degree \(j-s\) \cite[Thm.~8.3]{GL}. A Zariski
sheaf has no higher cohomology on a local scheme, so the displayed group can be nonzero
only for \(v-2s=j-s\), that is, for \(v=j+s\). If \(j-s<0\) the group vanishes.

To pass from the \(D_I\) to their union \(E\), use the Mayer--Vietoris triangle for two
closed subsets, which relates the cohomology with support in their intersection, in each
of them, and in their union. Iterating over the components expresses the cohomology with
support in \(E\) through the complexes with support in the \(s\)-fold intersections, each
shifted by \([s-1]\). Thus a class of degree \(v\) with support in an \(s\)-fold
intersection contributes in total degree \(a=v-s+1\), and only \(a=j+1\) can occur.
\end{proof}

\begin{proposition}[Detecting classes supported on a strict normal-crossings divisor]\label{prop:detect}
Let \(h:Y\to W\) be projective birational with \(Y\) regular integral and
\(E=(h^{-1}w)_{\red}\) a strict normal-crossings divisor.
Assume that \(H\) is pure at the closed points of all regular local schemes of dimension
less than \(d=\dim W\) that are flat and essentially of finite type over \(S\) and have
residue characteristic \(p\).
Let \(a>j+2\) and let \(x\in H^{a,j}_E(Y;\F_p)\) satisfy \(\capmap_Y(x)=0\). If there is a
Nisnevich cover \(\{Y_\nu\to Y\}\) such that the pullback of \(x\) to
\(H^{a,j}_{E\times_YY_\nu}(Y_\nu;\F_p)\) vanishes for every \(\nu\), then \(x=0\).
\end{proposition}
\begin{proof}
Let \(\mathcal K_Y=\fib(\capmap_Y)\). Since \(\capmap_Y(x)=0\), we can lift \(x\) to a class
\(\widetilde x\in H^{a,j}_E(Y;\mathcal K_Y)\). We compute this group by the coniveau
spectral sequence, that is, by filtering by the codimension in \(Y\) of the support.
Its first page has, in column \(c\) and total degree \(u\), the group
\[
   \bigoplus_{\substack{y\in E\\ \operatorname{ht}_Y y=c}}
       H^{u,j}_y\big(\Spec\mathcal O_{Y,y};\mathcal K_Y\big).
\]
This is the usual construction: one applies localization to successive closed subsets of
\(E\), separates the generic points of their differences, and passes to the filtered
colimit over the closed subsets. By the dimension formula,
\(\operatorname{ht}_Y y=d-\trdeg_{k}\kappa(y)\) for \(y\in E\), so only the columns
\(1\le c\le d\) occur.

Fix \(y\in E\) of height \(c\). As in the derivation of \eqref{eq:capker}, a computation on
a smooth dense open subscheme of the closure of \(y\) in the special fiber identifies the
target \(H^{u,j}_y(\Spec\mathcal O_{Y,y};\omega_{Y/S})\) of the cap product with
\(H^{u-2c,j-c}(\kappa(y);\F_p)\), and under this identification the composite of the Gysin
map of the closed point of \(\Spec\mathcal O_{Y,y}\) with the cap product is the identity.
If \(c<d\), the Gysin map is an isomorphism by the purity assumption in dimensions less
than \(d\). The cap product is then an isomorphism as well, so
\(H^{u,j}_y(\Spec\mathcal O_{Y,y};\mathcal K_Y)=0\) for all \(u\). Thus all columns with
\(c<d\) vanish. The spectral sequence reduces to the single column \(c=d\) and identifies
\(H^{u,j}_E(Y;\mathcal K_Y)\) with the direct sum of the groups
\(H^{u,j}_y(\Spec\mathcal O_{Y,y};\mathcal K_Y)\) over the points \(y\in E\) of height
\(d\). The projection to the summand of \(y\) is restriction to
\(\Spec\mathcal O_{Y,y}\). Moreover, on this local scheme the group with support in \(y\)
maps isomorphically to the group with support in \(E_y=E\times_Y\Spec\mathcal O_{Y,y}\),
because the other points of \(E_y\) have height less than \(d\) and contribute nothing, by
the same argument.

It remains to show that the component of \(\widetilde x\) at each point \(y\in E\) of
height \(d\) is zero. Choose a member \(Y'\to Y\) of the cover and a point \(y'\in Y'\)
over \(y\) with \(\kappa(y')=\kappa(y)\), and put \(T=\Spec\mathcal O_{Y',y'}\),
\(D=E\times_Y T\). By Nisnevich excision, after removing the other points of the fiber
over \(y\), pullback identifies the cohomology of \(\Spec\mathcal O_{Y,y}\) with support in
\(y\) with the cohomology of \(T\) with support in \(y'\). The map \(\capmap_T\) is the
pullback of \(\capmap_Y\) along the \'etale map \(T\to Y\); write \(\mathcal K_T\) for its
fiber. As before, enlarging the support from \(y'\) to \(D\) gives an isomorphism for
\(\mathcal K_T\). Consider the exact sequence
\[
              H^{a-1,j}_D(T;\omega_{T/S})\longrightarrow H^{a,j}_D(T;\mathcal K_T)
                    \longrightarrow H^{a,j}_D(T;\F_p).
\]
The first group vanishes by Lemma~\ref{lem:concentration}, since \(a-1>j+1\), so the second
map is injective. It sends the image of \(\widetilde x\) to the pullback of \(x\), which
is zero by the hypothesis on the cover. Hence the component of \(\widetilde x\) at \(y\)
is zero. As \(y\) was arbitrary, \(\widetilde x=0\) and therefore \(x=0\).
\end{proof}

\subsection{Purity modulo the residue prime}\label{sec:modpur}
\begin{theorem}\label{thm:point}
Assume Hypothesis~\ref{hyp:res}. Let \(W\) be regular local, flat and essentially of finite type over \(S=\Spec\Z_{(p)}\).
If \(i_w:w\hookrightarrow W\) is its closed point and \(\operatorname{char}\kappa(w)=p\),
then \(i_w^\triangle H_W=0\).
\end{theorem}
\begin{proof}
We argue by induction on \(d=\dim W\), simultaneously for all such \(W\) and all residue
fields arising on these essentially finite-type models.
For \(d=1\), \(W\) is the spectrum of a discrete valuation ring, and purity at its closed
point follows from \cite[Notation~4.3, Prop.~8.3 and Cor.~8.4]{FS}; see also
\cite[\S4.15--Cor.~4.17]{Jin}. The normal line of \(w\) can be trivialized by any
uniformizer, whether or not \(W\) is ramified over \(S\). Proposition~8.3 of \cite{FS} is a
statement about the purity map itself, in the form
\(\Sigma^{-2,-1}i_w^*\HZ_W\to i_w^!\HZ_W\), and Corollary~8.4 gives the same assertion
after reduction modulo \(p\).

Suppose \(d>1\) and that the theorem holds in dimensions less than \(d\). By
Proposition~\ref{prop:criterion} it suffices to prove that every element \(x\) of the
kernel in \eqref{eq:capker} vanishes when \(j\ge0\) and \(a>j+2\), for \(W\) and for each
\(\Spec R'\) of Lemma~\ref{lem:field}. We treat \(W\). The schemes \(\Spec R'\) satisfy the
same assumptions and also have dimension \(d\), so the same argument applies to them.

By Proposition~\ref{prop:cover} there are a projective \(U\)-admissible blowup
\(g:P\to W\) and a Nisnevich cover of \(P\) on whose members \(g^*x\) vanishes. The Rees
algebra of the blown-up ideal embeds into a polynomial ring over the domain \(R\), so
\(P\) is integral. The scheme \(P\) is excellent, and the closed subset \(B=(P_w)_{\red}\)
is nowhere dense and contains the singular locus of \(P\), because \(P\setminus B\cong U\)
is regular. The residue fields at the points of \(B\) are finitely generated over
\(\F_p\), hence \(F\)-finite. Hypothesis~\ref{hyp:res} therefore applies to \((P,B)\) and
gives a projective birational map \(\pi:Y\to P\). The composite \(h=g\pi:Y\to W\) is
projective and birational, and an isomorphism over \(U\). The scheme \(Y\) is regular and
integral, and \(E=(Y_w)_{\red}\) is a strict normal-crossings divisor. Pulling the cover of
\(P\) back to \(Y\) gives a Nisnevich cover of \(Y\) on whose members \(h^*x\) vanishes.

Next we check that \(\capmap_Y(h^*x)=0\). The cap products on \(W\) and on \(Y\) fit into
a square
\[
\begin{CD}
 H^{a,j}_w(W;\F_p) @>{\capmap_W}>> H^{a,j}_w(W;\omega_{W/S})\\
 @V{h^*}VV @VV{h^{\rm Gys}}V\\
 H^{a,j}_E(Y;\F_p) @>{\capmap_Y}>> H^{a,j}_E(Y;\omega_{Y/S}).
\end{CD}
\]
Here \(q_W\) and \(q_Y\) are the structure maps to \(S\), and the right vertical arrow is
the Gysin pullback along the lci morphism \(h\), induced by its fundamental class. The
square commutes because fundamental classes are compatible with the composition
\(q_Y=q_Wh\), where \(h\) has virtual relative dimension zero \cite[\S\S3.3, 4.1]{DJK}.
The left arrow is the pullback on cohomology with support of Section~\ref{sec:mod}. Since
\(\capmap_W(x)=0\), we get \(\capmap_Y(h^*x)=0\). Note that only the reduced closed fiber
\(E\) enters, as a support; the multiplicities of its components in \(Y_w\) play no role.

The local rings of \(Y\) at the points of \(E\) of height less than \(d\) are covered by
the induction hypothesis, so Proposition~\ref{prop:detect} applies and gives \(h^*x=0\).
By Lemma~\ref{lem:trace}, \(h^*\) has a left inverse, hence \(x=0\).
Proposition~\ref{prop:criterion} now gives \(i_w^\triangle H_W=0\), which completes the
induction.
\end{proof}

\begin{corollary}\label{cor:pairs}
Under Hypothesis~\ref{hyp:res}, every regular closed pair essentially of finite type
over \(\Z_{(p)}\) is pure for \(\HF\).
\end{corollary}
\begin{proof}
First let \(i:Z\hookrightarrow X\) be a local pair and write \(c:z\to Z\) for the inclusion
of the closed point. Both \(c\) and \(ic\) are pure for \(H\), by Theorem~\ref{thm:point}
in mixed characteristic and by \cite[App.~C]{DFJK} in equal characteristic. Since
fundamental classes are compatible with composition, \(\pur_{ic}\) is the composite of
\(\pur_c\) and \(c^!\pur_i\), up to an invertible Thom twist. As \(\pur_{ic}\) and
\(\pur_c\) are equivalences, so is \(c^!\pur_i\), that is,
\(c^!\big(i^\triangle H_X\big)=0\).
We now show \(i^\triangle H_X=0\) by induction on \(\dim Z\). By the induction hypothesis,
applied to the localizations at the points of \(Z\setminus\{z\}\), the restriction of
\(i^\triangle H_X\) to \(Z\setminus\{z\}\) vanishes. The localization triangle for \(z\)
and its open complement then gives \(i^\triangle H_X=0\). For a general pair, localize at
each point of \(Z\) and use that pullback to residue fields is jointly conservative
\cite[Lem.~2.15]{Jin}.
\end{proof}

\subsection{Arithmetic approximation and integral coefficients}\label{sec:finish}
\begin{lemma}[Arithmetic approximation]\label{lem:approx}
Let \(G\) be an absolute motivic spectrum. Purity for regular closed pairs essentially
of finite type over \(\Z_{(p)}\) implies purity for regular local pairs of mixed
characteristic \((0,p)\). If this holds for every prime, \(G\) is pure on all regular
Noetherian closed pairs.
\end{lemma}
\begin{proof}
Let \((\Spec A,\Spec A/I)\) be a regular local pair of mixed characteristic \((0,p)\). The
ideal \(I\) is generated by part of a regular system of parameters. Jin's approximation
argument \cite[Lem.~3.2 and proof of Prop.~3.3]{Jin} writes \(A\) as a filtered colimit
\(A=\varinjlim_\lambda A_\lambda\) of regular local rings essentially of finite type over
\(\Z_{(p)}\), together with ideals \(I_\lambda\subset A_\lambda\) such that
\(A_\lambda/I_\lambda\) is regular and \(\varinjlim A_\lambda/I_\lambda=A/I\). From some
stage on, the generators of \(I\) descend to part of a regular system of parameters of
\(A_\lambda\). The Koszul complexes on these generators then show that the transition
squares of closed immersions are Tor-independent, hence transverse. The transition maps
are affine, so by continuity and the compatibility of purity maps with transverse base
change, purity of \(G\) at every stage implies purity in the limit
\cite[Lem.~C.4]{DFJK}.

For a general regular closed pair \(Z\hookrightarrow X\), localize at each point of \(Z\).
As in the proof of Lemma~\ref{lem:field}, base change along the localization identifies the
localized cofiber of the purity map with the cofiber for the local pair. The local pair is
pure, by \cite[Thm.~C.1]{DFJK} in equal characteristic and by the first assertion in mixed
characteristic. Since pullback to residue fields is jointly conservative
\cite[Lem.~2.15]{Jin}, the pair \(Z\hookrightarrow X\) is pure. Finite Krull dimension was
used only for individual Noetherian local schemes and for finite-type models, which is why
no bound on the dimension of \(X\) is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:oriented}]
Let \(i:Z\hookrightarrow X\) be a regular closed pair essentially of finite type over
\(\Z_{(p)}\), and let \(K=i^\triangle\HZ_X\). We show \(K=0\) by treating \(K/p\) and
\(K[1/p]\) separately. Since \(i^\triangle\) is exact, \(K/p=i^\triangle(\HZ_X/p)\), which
vanishes by Corollary~\ref{cor:pairs}. Since \(i^\triangle\) preserves colimits,
\(K[1/p]=i^\triangle(\HZ_X[1/p])\). For a cellular absolute spectrum,
\cite[Cor.~1.5]{Jin} gives purity after inverting a set of primes containing every
positive residue characteristic of the scheme. For a scheme over \(\Z_{(p)}\) the set
\(\{p\}\) suffices, and \(\HZ_X\) is cellular, so \(K[1/p]=0\).
Now \(K/p=0\) means that multiplication by \(p\) is invertible on \(K\), whence
\(K=K[1/p]=0\). The argument is the same for every prime, including \(p=2\).
Lemma~\ref{lem:approx}, applied to \(G=\HZ\), gives the theorem.
\end{proof}
More generally, let \(f:T\to X\) be a smoothable lci morphism of regular Noetherian
schemes. Factoring \(f\) into a regular closed immersion followed by a smooth morphism and
using smooth purity, Theorem~\ref{thm:oriented} gives \(\Th(T_f)\otimes\HZ_T\simeq f^!\HZ_X\).

\par\smallskip\noindent\textbf{Example (strata of a ramified divisor).}\enspace
Suppose that in a regular Noetherian local ring \(A\) one has
\(\pi=u\prod_{\lambda=1}^{s}t_\lambda^{e_\lambda}\), with \(u\) a unit and the
\(t_\lambda\) distinct members of a regular system of parameters. For any nonempty
\(I\subseteq\{1,\ldots,s\}\), the immersion
\(i_I:Z_I=V(t_\lambda:\lambda\in I)\hookrightarrow X=\Spec A\) is a regular closed pair
of codimension \(|I|\). Under Hypothesis~\ref{hyp:res}, Theorem~\ref{thm:oriented} gives
\(\HZ_{Z_I}(-|I|)[-2|I|]\simeq i_I^!\HZ_X\), including when the residue characteristic
\(p\) divides every \(e_\lambda\) and \(u\) has no \(p\)-th root in the henselization.
For two distinct components the square of their inclusions is transverse. The normal
line pulls back to the normal line on the intersection, so compatibility of the two
Gysin equivalences with transverse base change identifies the extraordinary base change
map as an equivalence \cite[Thm.~3.2.21]{DJK}.

\section{Reduction to the dyadic Moore spectrum}\label{sec:sphere}

Assume Hypothesis~\ref{hyp:res}. For a regular Noetherian closed pair
\(i:Z\hookrightarrow X\), write \(T_i=\Th_Z(-N_{Z/X})\) and
\(C_i=i^\triangle\one_X\). Set \(L_T=\one_T/\eta\) and \(M_T=\one_T/2\).
For \(A\in\SH(T)\) write
\[
 V(A)=\fib\!\left(A\longrightarrow\lim_{n\ge1} A/\eta^n\right)
       \simeq\lim_{n\ge1} A(n)[n],\qquad V_T=V(M_T).
\]
Here \(A/\eta^n=\cofib(\eta^n:A(n)[n]\to A)\). The equivalence follows by taking
the limit of these cofiber sequences, with transition maps on the left given by
\(\eta\). In particular, \(V_T=0\) is equivalent to \(\eta\)-completeness of \(M_T\).

\begin{proposition}\label{prop:eta}
The spectra \(\MGL_X\) and \(L_X\) are pure for \(i\). The map
\(\eta:C_i(1)[1]\to C_i\) is an equivalence, \(C_i[1/2]=0\), and
\(i^\triangle M_X\simeq C_i/2\). There is a cofiber sequence in \(\SH(Z)\)
\begin{equation}\label{eq:vt}
 T_i\otimes V_Z\longrightarrow i^!V_X\longrightarrow i^\triangle M_X
                   \longrightarrow (T_i\otimes V_Z)[1].
\end{equation}
For a regular local pair of mixed characteristic \((0,p)\) with \(p\) odd,
\(C_i=0\).
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:oriented}, \(\HZ_X\) is pure for \(i\). Jin's comparison therefore gives
purity for \(\MGL_X\). It uses the integral identification of the slices of
\(\MGL\) with sums of twists of \(\HZ\) indexed by the Lazard ring, and the
convergence of the slice tower \cite[Lem.~4.16]{Jin}, \cite[Thm.~7.3]{BHchar}.

To prove purity for \(L\), first take a pair essentially of finite type over
\(\Z_{(p)}\). On each of \(T=X,Z\), the augmented \(\MGL_T\)-cobar construction
gives an equivalence
\begin{equation}\label{eq:cobar}
 L_T \simeq \Tot_{[n]\in\Delta}
       \bigl(L_T\otimes\MGL_T^{\otimes(n+1)}\bigr).
\end{equation}
Indeed \(L_T\) is bounded below for the homotopy \(t\)-structure. It is also
\(\eta\)-complete. To see this, its dual is a shift and twist of \(L_T\), so
\(\Map(P,L_T)=\Map(P\otimes L_T^\vee,\one_T)=0\) for every \(\eta\)-periodic
object \(P\). This orthogonality characterizes \(\eta\)-complete objects.
Over a finite-dimensional qcqs base, \(\MGL\)-completion agrees with
\(\eta\)-completion on bounded-below spectra \cite[Thm.~2.3(1)]{BO}.
This proves \eqref{eq:cobar}.

Each cobar term is pure on \(X\), by purity for one \(\MGL_X\) factor and the
tensor formula for the remaining cellular factors \cite[Lem.~2.11]{Jin}.
Apply \(i^!\) to \eqref{eq:cobar} on \(X\) and \(T_i\otimes-\) to
\eqref{eq:cobar} on \(Z\). Both functors preserve limits. Naturality in the
coefficient identifies \(\pur_i(L_X)\) with the totalization of the canonical
purity maps on the cobar terms, so it is an equivalence. Arithmetic approximation
(Lemma~\ref{lem:approx}) gives the same result on all regular Noetherian pairs.

Exactness of \(i^\triangle\) and compatibility with the invertible twist
\((1)[1]\) give \(C_i/\eta\simeq i^\triangle L_X=0\) and
\(C_i/2\simeq i^\triangle M_X\). Thus \(\eta\) is invertible on both \(C_i\)
and \(i^\triangle M_X\). Since \(i^\triangle\) commutes with colimits and
invertible twists, \(C_i[1/2]\simeq i^\triangle(\one_X[1/2,\eta^{-1}])\).
The coefficient on the right is the minus summand of \(\one_X[1/2]\),
which satisfies absolute purity \cite[Thm.~3.6]{DFJK}.

The functor \(V\) is exact and is the identity on \(\eta\)-periodic objects.
It commutes with tensoring by \(T_i\). It also commutes with \(i^!\), because
\(i^!\) preserves limits and the twists \((n)[n]\) come from the base.
Applying \(V\) to the defining cofiber sequence
\(T_i\otimes M_Z\to i^!M_X\to i^\triangle M_X\) gives \eqref{eq:vt}.

Finally, on a mixed-characteristic local pair with residue characteristic \(p\),
purity after inverting \(p\) gives \(C_i[1/p]=0\) \cite[Thm.~1.4]{Jin}.
If \(p\) is odd, every class in a mapping group from a compact generator to
\(C_i\) is killed by a power of \(2\) and by a power of \(p\). These powers
are coprime, so all such classes vanish and \(C_i=0\).
\end{proof}

\section{Dyadic specialization}\label{sec:dyadic-specialization}

Let \(A\) be a rank-one valuation ring of mixed characteristic \((0,2)\), with
fraction field \(K\), residue field \(k\), and \(C=\cd_2 K<\infty\). Then \(K\) is
non-orderable. The rank-one hypothesis gives \(K=A[1/2]\) and
\(\sqrt{2A}=\mathfrak m_A\). Write \(j:\Spec K\hookrightarrow\Spec A\) and
\(i:\Spec k\hookrightarrow\Spec A\) for the open and closed immersions.
We use \(M_T=\one_T/2\), \(G=(\Gm,1)=S^{1,1}\), and
\(S^{a,b}=S^{a-b,0}\wedge G^b\), where powers of \(G\) are smash powers.
For \(E\in\SH(T)\), write \(\Gamma(T,E)=\Map_{\SH(T)}(\one_T,E)\) for its spectrum
of sections. On a smooth test \(T\to B\), smooth adjunction identifies
\(\Gamma(T,E_T)\) with the mapping spectrum from \(\Sigma^\infty_+T\) to \(E_B\)
when \(E_T\) is pulled back from \(B\). The index in \(\pi_s\) is the simplicial degree.

\subsection{The affine generic-fiber estimate}\label{sec:affine}

\begin{proposition}\label{prop:affine}
Let \(K\) be any field of characteristic zero with \(C=\cd_2 K<\infty\), and let
\(V/K\) be smooth affine of dimension at most \(d\). Then
\begin{equation}\label{eq:affine}
 \pi_u\Gamma(V,G^m M_K)=0
 \qquad\text{for }m>C+d+\max(u,0).
\end{equation}
\end{proposition}

\begin{proof}
Over the characteristic-zero field \(K\), the mod-\(2\) Moore spectrum \(M_K\) is very
effective and satisfies \(4\,\id_{M_K}=0\): indeed, \(2\,\id_{M_K}\) factors through the
boundary map \(M_K\to\Sigma^{1,0}\one_K\), which is annihilated by multiplication by \(2\).
Consequently, the inverse tower \(\dots\xrightarrow{2}M_K\xrightarrow{2}M_K\) is pro-zero, so
\(M_K\) is derived \(2\)-complete. Since \(\vcd_2 K\le C\), applying \cite[Thm.~5.1]{BHeta}
to the \(2\)-complete very effective spectrum \(M_K\) shows that \(M_K\) is \(\eta\)-complete.
The slice completion of \(\one_K\) agrees with its \(\eta\)-completion
\cite[Thm.~3.50]{RSO}. Both completions are exact: the finite slice truncations
and the cofibers of \(\eta^n\) are exact, and limits in a stable category are exact.
Taking the cofiber of multiplication by \(2\) gives the same comparison for \(M_K\).
Its \(\eta\)-completeness therefore identifies \(M_K\) with the limit of its finite
slice truncations.

Since \(M_K\) is effective, it has no negative slices. In weight \(q\ge0\), the \(q\)-th
slice of the motivic sphere spectrum is \(\Sigma^{2q,q}H\Z\) tensored with the normalized
cobar complex in internal degree \(2q\) of the Hopf algebroid \((MU_*,MU_*MU)\)
\cite[Thm.~2.12]{RSO}, \cite[\S5]{BEO}. In cochain degree \(r\), this complex is finitely
generated free over \(\Z\) and is built from \(r\) reduced cooperation factors, each
contributing at least \(2\) to the internal degree; hence \(0\le r\le q\). By exactness of
the slice functors, taking the cofiber of multiplication by \(2\) replaces \(H\Z\) with
\(H\F_2\). Filtering this finite complex by cochain degree therefore builds \(s_q M_K\) from
finite direct sums of \(\Sigma^{2q-r,q}H\F_2\) with \(0\le r\le q\); in particular, the first
suspension index \(h=2q-r\) is nonnegative.

Consider the Beilinson--Lichtenbaum comparison on the small Zariski site of \(V\), obtained
by restricting the comparison on smooth \(K\)-schemes to Zariski opens of \(V\)
\cite[\S1.4]{HW}, \cite[Thms.~6.16--6.17]{Voe}. Its left-hand side computes the motivic
cohomology represented by \(H\F_2\) on smooth \(K\)-schemes. For any weight \(w\ge0\), it
identifies the mod-\(2\) motivic complex with \(\tau_{\le w}R\epsilon_*\mu_2^{\otimes w}\),
where \(\epsilon:V_{\et}\to V_{\Zar}\) is the change-of-site morphism. For every affine open
\(U\subseteq V\), affine vanishing over a separable closure of \(K\) \cite[Tag~0F0V]{Stacks}
together with the Hochschild--Serre spectral sequence gives
\(H^v_{\et}(U,\mu_2^{\otimes w})=0\) for \(v>C+d\): the geometric \'etale cohomological
dimension is at most \(d\), and the Galois cohomology of the resulting \(2\)-primary torsion
modules vanishes above degree \(C\). Sheafifying on the basis of affine opens yields
\(R^v\epsilon_*\mu_2^{\otimes w}=0\) for \(v>C+d\). Thus, whenever \(w\ge C+d\), the
truncation \(\tau_{\le w}R\epsilon_*\mu_2^{\otimes w}\) coincides with the full complex
\(R\epsilon_*\mu_2^{\otimes w}\). Applying affine vanishing once more to \(V\) itself gives
\(H^{v,w}_{\mot}(V,\F_2)=0\) for \(v>C+d\) and \(w\ge C+d\).

In homotopy degree \(u\), a graded piece \(\Sigma^{h,q}H\F_2\) of \(s_q M_K\) yields
\[
 \pi_u\Gamma(V,G^m\Sigma^{h,q}H\F_2)=H^{m+h-u,\,m+q}_{\mot}(V,\F_2).
\]
Under the bound in~\eqref{eq:affine}, the weight \(m+q\) is at least \(C+d\) and the
cohomological degree \(m+h-u\) strictly exceeds \(C+d\). The finite cochain filtration of
\(s_q M_K\) therefore gives \(\pi_u\Gamma(V,G^m s_q M_K)=0\) for all \(q\ge0\). Set
\(T_q=\cofib(f_q M_K\to M_K)\). From \(T_0=0\) and the cofiber sequences
\(s_q M_K\to T_{q+1}\to T_q\), induction on \(q\) shows that \(\pi_u\Gamma(V,G^m T_q)=0\)
for all \(q\ge0\), and the associated long exact sequence shows that the transition maps
\(\pi_{u+1}\Gamma(V,G^m T_{q+1})\to\pi_{u+1}\Gamma(V,G^m T_q)\) are surjective. Surjectivity
implies \(\lim^1_q\pi_{u+1}\Gamma(V,G^m T_q)=0\). Since \(M_K\simeq\lim_q T_q\), smashing
with \(G^m\) is an equivalence, and \(\Gamma(V,-)\) preserves limits, the Milnor exact
sequence establishes~\eqref{eq:affine}.
\end{proof}

\subsection{A connective representative over the valuation ring}\label{sec:connective}

We use the framed reconstruction of \(\SH(A)\), which holds over an arbitrary base scheme
\cite[Lem.~16 and Thm.~18]{HoyFramed}. Let \(H_m\) be the framed \(S^1\)-spectrum forming
the \(0\)-th \(G\)-level of \(j_*G^m M_K\). By adjunction on smooth suspension spectra, its
value on any smooth affine \(A\)-scheme \(V\) is
\[
 H_m(V)=\Gamma(V_K,G^m M_K).
\]

\begin{proposition}\label{prop:connective}
For every \(m\ge0\), the Nisnevich homotopy sheaves of \(H_m\) vanish in negative simplicial
degrees. Consequently, the objectwise connective cover \(P_m=\tau^{\mathrm{obj}}_{\ge0}H_m\)
is an additive presheaf of spectra with framed transfers, and the canonical morphism
\(P_m\to H_m\) is a Nisnevich equivalence on smooth \(A\)-schemes.
\end{proposition}

\begin{proof}
Let \(X\) be the henselization of a local essentially smooth \(A\)-scheme. If the closed
point of \(X\) lies over \(\Spec K\), then \(X\) is a henselian local essentially smooth
\(K\)-scheme, and the vanishing of \(\pi_u H_m(X)\) for \(u<0\) follows from stable
connectivity over the field \(K\). Otherwise, the closed fiber \(X_k\) is the spectrum of a
henselian regular local ring, hence is integral; let \(\xi\) be its generic point.

The presheaf of mapping spectra \(T\mapsto\Gamma(T_K,G^m M_K)\) on qcqs \(A\)-schemes is
finitary, Nisnevich-local, and \(\A^1\)-invariant. Indeed, finitarity and cdh descent of a
represented cohomology theory on qcqs schemes are given by \cite[Lem.~3.4.1]{EHIKcdh};
forming the generic fiber commutes with cofiltered limits of qcqs schemes along affine
transition morphisms; and \(\A^1\)-invariance follows by smooth adjunction along the
projection \(T\times\A^1\to T\). Over any field \(L\), the unit \(\one_L\) and its mod-\(2\)
Moore cofiber \(M_L\) are connective, and smashing with \(G^m\) preserves the difference
between the two bigrading indices; hence Morel's connectivity theorem
\cite[Thm.~2.3(1)]{HoyMorel} gives the vanishing of negative simplicial homotopy groups over
\(L\).

For any integer \(u\), apply Gersten injectivity in degree \(0\) to the finitary Nisnevich
sheaf of pointed spaces \(\Omega^\infty\Sigma^{-u}H_m\). Its \(\A^1\)-invariance implies
deflatability, and since the homotopy groups are abelian groups, the trivial-kernel
conclusion of \cite[Lem.~3.5 and Prop.~3.6]{BK} yields an injection
\(\pi_u H_m(X)\hookrightarrow\pi_u H_m(X_\xi)\), where \(X_\xi=\Spec\mathcal O_{X,\xi}\).

We verify that \((X_\xi)_K\) is a cofiltered limit of spectra of finite products of fields.
Write \(X\) as the cofiltered limit of pointed affine \'etale neighborhoods
\((V_\alpha,y_\alpha)\) on smooth \(A\)-models, and localize each \(V_\alpha\) at the image
\(\xi_\alpha\) of \(\xi\). Because \(\mathcal O_{V_\alpha,y_\alpha}\to\mathcal O(X)\) is
faithfully flat, the induced map on closed fibers
\(\mathcal O_{(V_\alpha)_k,y_\alpha}\to\mathcal O_{X_k}\) is a faithfully flat homomorphism
of regular local domains and is therefore injective; thus \(\xi_\alpha\) is the generic point
of the irreducible component of \((V_\alpha)_k\) containing \(y_\alpha\). Choosing \'etale
coordinates on an open neighborhood of \(\xi_\alpha\) exhibits
\(\mathcal O_{V_\alpha,\xi_\alpha}\) as a localization of an \'etale algebra of finite
presentation over \(A[x_1,\ldots,x_d]_{\mathfrak m_A A[x_1,\ldots,x_d]}\). The latter ring is
the Gauss valuation ring of \(K(x_1,\ldots,x_d)\): dividing any nonzero polynomial by a
coefficient of minimal valuation makes it primitive, which gives the assertion for any
fraction of two polynomials. The Gauss valuation has the same rank-one value group as \(A\),
so inverting \(2\) yields the field \(K(x_1,\ldots,x_d)\). Consequently,
\(\mathcal O_{V_\alpha,\xi_\alpha}[1/2]\) is a localization of an \'etale algebra of finite
presentation over \(K(x_1,\ldots,x_d)\), hence a finite product of finite separable field
extensions (possibly empty). Since localization at \(\xi\) and inverting \(2\) commute with
filtered colimits of rings, continuity of \(T\mapsto\Gamma(T_K,G^m M_K)\) and connectivity
over fields imply \(\pi_u H_m(X_\xi)=0\) for all \(u<0\), and therefore \(\pi_u H_m(X)=0\)
for all \(u<0\). Notice that this argument uses no discreteness assumption on the valuation.

Now set \(P_m=\tau^{\mathrm{obj}}_{\ge0}H_m\). Since \(\tau_{\ge0}\) preserves finite
products, \(P_m\) remains additive as a presheaf of spectra with framed transfers, and the
stalk computation shows that \(P_m\to H_m\) induces an equivalence on all Nisnevich stalks.
A smooth affine \(A\)-scheme of relative dimension at most \(d\) has Krull dimension
at most \(2d+1\), because any strictly increasing chain of prime ideals contains at most
\(d+1\) primes in each of the two fibers over \(\Spec A\). Its small Nisnevich topos
has finite homotopy dimension by \cite[Thm.~3.18]{CM}, so its stalks detect equivalences.
Smooth affines form a basis, and hence \(P_m\to H_m\) is a Nisnevich equivalence.
\end{proof}

In particular, \(P_m\) and \(H_m\) have the same motivic pullback to \(\Spec k\). On
pro-smooth affine \(A\)-schemes we evaluate \(P_m\) by filtered colimit; in every degree
\(u\ge0\), its homotopy groups agree with those of \(H_m\).

\subsection{Framed specialization on a smooth affine lift}\label{sec:specialization}

Let \(W/A\) be a smooth affine scheme, set \(W_0=W_k\), and define the affine henselizations
\[
 U_p=(W\times_A\Delta_A^p)^h_{(W\times_A\Delta_A^p)_k},
\]
evaluated by filtered colimit over affine \'etale neighborhoods of \((W\times_A\Delta_A^p)_k\)
in \(W\times_A\Delta_A^p\). Write \(\Sing F(V)=|F(V\times\Delta^\bullet)|\), and denote by
\(i_{\mathrm{pre}}^*\) the left adjoint on additive framed spectral presheaves induced by
base change of framed correspondences along \(i\).

\begin{proposition}\label{prop:spec}
Let \(P\) be an additive framed spectral presheaf on smooth \(A\)-schemes, replaced by the
additive left Kan extension of its restriction to smooth affine \(A\)-schemes with framed
correspondences. Then there is a natural equivalence
\begin{equation}\label{eq:spec}
 |P(U_\bullet)|\ \simeq\ \Sing(i_{\mathrm{pre}}^* P)(W_0).
\end{equation}
\end{proposition}

Note that the left Kan extension replacement agrees with \(P\) on all smooth affine
\(A\)-schemes and is therefore Nisnevich equivalent to \(P\) on all smooth \(A\)-schemes by
the finite-homotopy-dimension argument of Subsection~\ref{sec:connective}; on the right-hand
side of~\eqref{eq:spec} we always apply this replacement before forming
\(i_{\mathrm{pre}}^*\).

\begin{proof}
The comparison map in~\eqref{eq:spec} is constructed by restriction to the closed fiber: for
every affine \'etale neighborhood \(V\) in the henselization system of \(U_p\), compose the
adjunction unit \(P(V)\to(i_{\mathrm{pre}}^* P)(V_k)\) with restriction along the
distinguished section \(W_0\times_k\Delta_k^p\to V_k\). These composites are compatible with
refinements and simplicial operators, hence induce a morphism
\(|P(U_\bullet)|\to\Sing(i_{\mathrm{pre}}^* P)(W_0)\) upon passing to filtered colimits and
geometric realizations.

Both sides of~\eqref{eq:spec} commute with all colimits of additive spectral presheaves on
the category of smooth affine \(A\)-schemes with framed correspondences: in spectra, finite
products coincide with finite coproducts, so colimits of additive spectral presheaves are
computed objectwise. The category is generated under colimits by suspensions and
desuspensions of the additive spectral Yoneda objects. For a smooth affine \(Y/A\), the
Yoneda object evaluates to the connective spectrum associated to the group completion of the
additive \(E_\infty\)-space \(h_A^{\mathrm{fr}}(Y)=\Corr^{\mathrm{fr}}_A(-,Y)\), and
\(i_{\mathrm{pre}}^*\) sends it to the corresponding generator for \(Y_k\). Since group
completion commutes with geometric realizations and filtered colimits, it suffices to prove
the analogous equivalence on underlying spaces for \(h_A^{\mathrm{fr}}(Y)\). Evaluating
\(h_A^{\mathrm{fr}}(Y)\) directly on the affine scheme \(U_p\) agrees with the filtered
colimit over \'etale neighborhoods, because finite syntomic algebras, morphisms to \(Y\), and
algebraic \(K\)-theory paths providing tangential framings descend along filtered colimits of
rings (equivalently, one may keep each source as a diagram of affine \'etale neighborhoods
throughout).

For any presheaf of spaces \(D\) on affine \(A\)-schemes, there is a natural equivalence
\begin{equation}\label{eq:bisimp}
 |D(U_\bullet)|\ \longrightarrow\ \big|\,p\longmapsto \Sing D(U_p)\,\big|.
\end{equation}
Indeed, for each fixed \(r\ge0\), the projection \(U_p\times_A\Delta_A^r\to U_p\) induces an
equivalence after geometric realization in \(p\), with inverse induced by a vertex section
\(v_0\). Specifically, for each \(p\)-simplex \(\theta:[p]\to[1]\), the regular function
\(f_\theta=\sum_{\theta(j)=1}t_j\) pulled back from \(\Delta_A^p\) to \(U_p\) defines a
linear contraction of the \(\Delta_A^r\)-coordinate onto \(v_0\) while keeping the
\(U_p\)-coordinate fixed; these maps assemble into a simplicial homotopy on
\(D(U_\bullet\times_A\Delta_A^r)\). Realizing also in \(r\) yields~\eqref{eq:bisimp}. The
same argument applies to \(W_0\times_k\Delta_k^\bullet\).

On affine \(A\)-schemes, the natural map
\(\Sing h^{\mathrm{nfr}}(Y)\to\Sing h^{\mathrm{fr}}(Y)\) from normally framed to
tangentially framed correspondences is an equivalence \cite[Cor.~2.3.25]{EHKSY}. Combining
this with~\eqref{eq:bisimp} reduces~\eqref{eq:spec} for \(h^{\mathrm{fr}}(Y)\) to the
corresponding comparison for \(h^{\mathrm{nfr}}(Y)\). For smooth affine \(Y/A\), the presheaf
\(h^{\mathrm{nfr}}(Y)\) is a filtered colimit of disjoint unions of smooth quasi-projective
\(A\)-schemes, compatibly with base change \cite[Thm.~5.1.5]{EHKSY}. Since any prescribed
affine boundary or simplex meets only finitely many open-and-closed summands, we may pass to
their finite disjoint union and reduce to a single smooth quasi-projective (in particular,
separated and quasi-compact) \(A\)-scheme \(D\).

We claim that the map of simplicial sets
\(D(U_\bullet)\to D(W_0\times_k\Delta_k^\bullet)\) is a trivial Kan fibration, i.e., it has
the right lifting property against every boundary inclusion
\(\partial\Delta^p\hookrightarrow\Delta^p\). Fix \(p\ge0\) and put \(R=\mathcal O(U_p)\),
\(I=\mathfrak m_A R\), and \(J=(t_0\cdots t_p)R\) (with \(J=R\) for \(p=0\)). Since
henselization of pairs commutes with quotients, the quotients \(R/t_j R\) are the coordinate
rings of the henselized faces. On \(W\times_A\Delta_A^p\), the scheme-theoretic union of any
collection of coordinate hyperplanes is cut out by the product of their equations, and the
same holds after passing to the quotient by another face. Flatness of the henselization
preserves these ideal intersections, so repeated gluing of closed affine subschemes glues a
compatible tuple of morphisms on the faces into a unique morphism \(\Spec(R/J)\to D\).
Because the prescribed simplex \(\Spec(R/I)\to D\) agrees on \(\Spec(R/(I+J))\), the ring
fiber product \(R/(I\cap J)\cong R/I\times_{R/(I+J)}R/J\) glues the two morphisms into a
morphism \(\Spec(R/(I\cap J))\to D\).

Since \((R,I)\) is a henselian pair and \(I\cap J\subseteq I\), the pair \((R,I\cap J)\) is
also henselian: for any finite \(R\)-algebra, an idempotent modulo \(I\cap J\) lifts first
modulo \(I\), and uniqueness of idempotent lifting modulo the induced henselian ideal of
\(R/(I\cap J)\) ensures that the lift recovers the prescribed idempotent modulo \(I\cap J\).
The base change \(D_R\) is smooth, quasi-compact, and separated over \(R\), hence has affine
diagonal. The henselian lifting theorem \cite[Prop.~2.1.4 and Ex.~2.1.5]{BC}---which applies
to arbitrary (not necessarily Noetherian) henselian pairs---therefore lifts the morphism to
\(\Spec R\to D\). This proves the boundary lifting property; passing to filtered colimits
over the representing stages and applying the comparison of framed correspondences completes
the proof of~\eqref{eq:spec}.
\end{proof}

\begin{corollary}\label{cor:framed-localization}
Over the field \(k\), there is a canonical equivalence
\(L_{\mot}(i_{\mathrm{pre}}^* P_m)\simeq L_{\Nis}\Sing(i_{\mathrm{pre}}^* P_m)\). Moreover,
for any smooth integral \(k\)-scheme, evaluation at its function field yields the same
homotopy groups before and after Nisnevich localization.
\end{corollary}

\begin{proof}
The homotopy presheaves of \(\Sing(i_{\mathrm{pre}}^* P_m)\) on smooth \(k\)-schemes are
\(\A^1\)-invariant, additive, and carry quasi-stable classical framed transfers via the
functor \(\lambda\) from classical to tangentially framed correspondences, which sends the
suspension correspondence \(\sigma_X\) to the identity and preserves sums of correspondences
with disjoint supports (see the discussion following \cite[Thm.~3.4.8]{EHKSY}). By
\cite[Prop.~3.2.14]{EHKSY}, forgetting framed transfers commutes with Nisnevich and motivic
localization. Strict \(\A^1\)-invariance over an arbitrary field \cite[Thm.~7.1]{Druzhinin}
therefore applies to the Nisnevich sheafifications of these homotopy presheaves.

Moreover, \(i_{\mathrm{pre}}^* P_m\) is objectwise connective: its right adjoint (restriction
along base change) preserves objectwise coconnective presheaves, so \(i_{\mathrm{pre}}^*\)
preserves objectwise connective presheaves by orthogonality in the objectwise
\(t\)-structure, and geometric realization also preserves connectivity. For any smooth
\(k\)-scheme \(T\), the Nisnevich descent spectral sequences on \(T\) and \(T\times\A^1_k\)
have bounded cohomological dimension and hence converge strongly (alternatively, one may use
Postnikov truncations and finite Krull dimension on each smooth \(k\)-scheme). It follows
that \(L_{\Nis}\Sing(i_{\mathrm{pre}}^* P_m)\) is already \(\A^1\)-invariant, hence agrees
with \(L_{\mot}(i_{\mathrm{pre}}^* P_m)\).

Finally, at the generic point of a smooth integral \(k\)-scheme, any \'etale neighborhood
admitting a rational section acquires a section over a nonempty Zariski open by finite
presentation. Thus the Nisnevich stalk at the function field is simply the colimit over
nonempty Zariski opens, and evaluation there induces the same homotopy groups before and
after Nisnevich localization.
\end{proof}

\subsection{Stabilization}\label{sec:stable}

\begin{lemma}\label{lem:torus}
Let \(E\) be a Nisnevich-local \(\A^1\)-invariant presheaf of spectra over a field \(k\).
For every \(l\ge0\) and every \(s\in\Z\), the restriction map
\[
 \pi_s E(\Gm^l)\longrightarrow \pi_s E\big(k(x_1,\ldots,x_l)\big)
\]
is injective.
\end{lemma}

\begin{proof}
We prove more generally that for every smooth \(k\)-scheme \(T\) and every nonzero Laurent
polynomial \(h\in k[x_1^{\pm1},\ldots,x_l^{\pm1}]\), restriction from \(T\times\Gm^l\) to
\(T\times D(h)\) is injective on \(\pi_s E\). We induct on \(l\), the case \(l=0\) being
trivial. For \(l\ge1\), multiply \(h\) by a Laurent monomial so that it becomes a polynomial
\(\widetilde h\) in \(x_l\) whose constant term \(c\in k[x_1^{\pm1},\ldots,x_{l-1}^{\pm1}]\)
is nonzero. Applying the induction hypothesis with parameter scheme \(T\times\Gm\) shows that
restriction to \(T\times W\times\Gm\) is injective on \(\pi_s E\), where
\(W=D(c)\subseteq\Gm^{l-1}\).

Inside \(\A^1_W\), the closed subscheme \(F=V(\widetilde h)\) is disjoint from the zero
section because \(c\) is invertible on \(W\). Zariski excision identifies
\(\mathbb G_{m,W}/(\mathbb G_{m,W}\setminus F)\) with \(\A^1_W/(\A^1_W\setminus F)\). The
quotient map from \((\mathbb G_{m,W})_+\) factors through \((\A^1_W)_+\), and
\(\A^1\)-contraction onto the zero section provides a null-homotopy. Smashing with \(T_+\)
and passing to the resulting fiber sequence shows that restriction from
\(T\times\mathbb G_{m,W}\) to \(T\times(\mathbb G_{m,W}\setminus F)\) is injective on
\(\pi_s E\). Since \(\mathbb G_{m,W}\setminus F=D(c\widetilde h)\subseteq D(h)\), it follows
that restriction from \(T\times\Gm^l\) to \(T\times D(h)\) is injective on \(\pi_s E\),
completing the induction. As principal opens are cofinal at the generic point of \(\Gm^l\),
passing to the filtered colimit gives injectivity into \(\pi_s E(k(x_1,\ldots,x_l))\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:link}]
Set \(D_m=L_{\mot}(i_{\mathrm{pre}}^* P_m)\) in framed \(S^1\)-spectra over \(k\). Fix
\(l\ge0\) and evaluate \(D_m\) at the function field \(k(x_1,\ldots,x_l)\) of the split
\(l\)-torus \(\mathbb G_{m,k}^l\). Principal affine opens \(W_0\subseteq\mathbb G_{m,k}^l\)
form a cofinal system of neighborhoods of the generic point. Lifting the defining polynomial
from \(k\) to \(A\) yields a smooth affine \(A\)-scheme \(W\) of relative dimension \(l\)
with closed fiber \(W_0\). In simplicial degree \(p\), each affine \'etale neighborhood \(V\)
in the henselization system of \(U_p\) has generic fiber \(V_K\) smooth affine over \(K\) of
dimension at most \(l+p\). For \(u<0\), we have \(\pi_u P_m(U_p)=0\) by definition of
\(P_m\); for \(u\ge0\), Proposition~\ref{prop:affine} gives \(\pi_u P_m(U_p)=0\) whenever
\(m>C+l+p+u\). In total degree \(s\) of the skeletal spectral sequence for the connective
simplicial spectrum \(p\mapsto P_m(U_p)\), every contributing term satisfies \(p+u=s\) with
\(0\le p\le s\), and the first-quadrant spectral sequence converges strongly. Taking
\(m=N+l\), the vanishing condition becomes \(N>C+s\), independent of \(l\) and \(p\); for
\(s<0\), connectivity gives vanishing for all \(N\ge0\). Passing to the colimit over \(W_0\)
and combining Proposition~\ref{prop:spec} with Corollary~\ref{cor:framed-localization} yields
\begin{equation}\label{eq:generic-vanishing}
 \pi_s D_{N+l}\big(k(x_1,\ldots,x_l)\big)=0
\end{equation}
whenever \(s\ge0\) and \(N>C+s\), or \(s<0\) and \(N\ge0\).

By Lemma~\ref{lem:torus},~\eqref{eq:generic-vanishing} implies
\(\pi_s D_{N+l}(\Gm^l)=0\). Since the unit section \(\Spec k\to\Gm\) splits off \(\one_k\)
from \((\Gm)_+\), the smash power \(G^{\wedge l}\) is a direct summand of \((\Gm^l)_+\), so
the mapping group out of \(G^{\wedge l}\) is a direct summand of that out of \((\Gm^l)_+\).
In \(\SH^{S^1,\mathrm{fr}}(A)\), the \(\Omega_G\)-spectrum representing \(G^N j_* M_K\) has
\(l\)-th level \(H_{N+l}\). Applying \(i^*\) levelwise yields a \(G\)-prespectrum in
\(\SH^{S^1,\mathrm{fr}}(k)\) whose \(G\)-spectrification represents \(G^N i^* j_* M_K\) by
framed reconstruction \cite[Lem.~16 and Thm.~18]{HoyFramed}, \cite[\S\S3.2 and~3.5]{EHKSY};
by Proposition~\ref{prop:connective}, its \(l\)-th level is canonically identified with
\(D_{N+l}=L_{\mot}(i_{\mathrm{pre}}^* P_{N+l})\).

Evaluating maps out of the simplicial sphere \(S^{s,0}\), the \(G\)-spectrification is
computed by the sequential colimit of the \(l\)-fold \(G\)-loops \(\Omega_G^l D_{N+l}\).
Here \(\Omega_G\) commutes with filtered colimits in \(\SH^{S^1,\mathrm{fr}}(k)\): on a
smooth \(k\)-scheme \(T\), \((\Omega_G F)(T)\) is the fiber of restriction along the unit
section \(T\to T\times\Gm\), and filtered colimits preserve Nisnevich excision squares,
\(\A^1\)-invariance, and fibers of spectra. The sequential colimit formula for
\(G\)-spectrification is \cite[Lem.~D.3]{DKO}, using that cyclic symmetry of \(G\) is
inherited from \(\mathbb P^1\simeq S^1\wedge G\) after simplicial stabilization. By
adjunction, maps in \(\SH^{S^1,\mathrm{fr}}(k)\) out of the free framed suspension of
\(G^{\wedge l}\) agree with maps out of \(G^{\wedge l}\) into the underlying presheaf
\(D_{N+l}\), which vanish by~\eqref{eq:generic-vanishing} and Lemma~\ref{lem:torus}. This
proves Theorem~\ref{thm:link}.
\end{proof}

\section{The dyadic tower on arithmetic schemes}\label{sec:dyadic-tower}

\subsection{Uniform bounds on valuation rings}

Set \(S=\Spec\Z_{(2)}\), \(R_0=\Z_{(2)}[x]/(x^2+x+2)\), and \(K_0=\Q(\sqrt{-7})\). The
discriminant \(-7\) is a unit in \(\Z_{(2)}\), and \(x^2+x+2\equiv x(x+1)\pmod 2\) has two
distinct roots in \(\F_2\); hence \(\{\Spec R_0\to S,\;\Spec\Q\to S\}\) is a Nisnevich cover
of \(S\). For each \(S\)-scheme \(X\) and fixed integers \(n,a,b\), define the mapping
spectrum
\[
 F_n^{a,b}(X)=\Map_{\SH(X)}(S^{a,b},G^n M_X).
\]
For fixed \(n,a,b\), the functor \(F_n^{a,b}\) is a finitary cdh sheaf on qcqs
schemes over \(S\) \cite[Lem.~3.4.1]{EHIKcdh} and satisfies integral Milnor excision
\cite[Cor.~1.2]{EHIKmilnor}, as it is represented by the pullback of \(S^{-a,-b}G^n M\).

The resolution needed in this section is the characteristic-\(2\) case of
Hypothesis~\ref{hyp:res}, applied to integral schemes of finite type over \(\F_2\).
It enters when a valuation ring is approximated by smooth algebras.

\begin{lemma}\label{lem:val}
Fix integers \(a,b\) and nonnegative integers \(r,t\). Assume the characteristic-\(2\) case of
Hypothesis~\ref{hyp:res}. Then there exists \(n_0=n_0(a,b,r,t)\) such that for every \(n\ge n_0\)
and every valuation ring \(R\) over \(R_0\) of rank at most \(r\) whose residue fields at all
prime ideals have transcendence degree at most \(t\) over the relevant ground field
(\(K_0\) or \(\F_2\)), we have \(\pi_0 F_n^{a,b}(R)=0\).
\end{lemma}

\begin{proof}
We proceed by induction on the rank \(r\).

\emph{Rank \(0\) (fields).} For any field \(F/K_0\) of transcendence degree at most \(t\), we
have \(\cd_2 F\le t+2\), because \(K_0\) is a totally imaginary number field
(\(\cd_2 K_0\le2\)) and cohomological dimension obeys the transcendence-degree bound and
monotonicity under algebraic extensions \cite[Ch.~II, \S4.2 Prop.~11 and \S4.4 Prop.~13]{Serre}.
Applying Proposition~\ref{prop:affine} with \(d=0\), \(m=n-b\), and \(u=a-b\) gives
\(\pi_0 F_n^{a,b}(F)=0\) uniformly for all \(n>b+t+2+\max(a-b,0)\). For fields \(F/\F_2\) of
transcendence degree at most \(t\), \cite[Cor.~D.2]{BEMattis} yields a uniform lower bound on
\(n\) ensuring \(\pi_0 F_n^{a,b}(F)=0\): in their notation, take contraction index \(0\),
homotopy degree \(a-b\le\max(a-b,0)\), and \(E=G^{n-b}M_{\F_2}\), which is \(2\)-primary
torsion and lies in \(G^{n-b}\SH(\F_2)^{\veff}\) (nonnegative powers of \(G\) preserve very
effectivity, since \(G=\cofib(\one\to(\Gm)_+)\) and \(\SH^{\veff}\) is closed under smash
products and cofibers). For non-finitely generated extensions, field evaluation commutes with
the filtered union of finitely generated subextensions over \(\F_2\).

\emph{Mixed-characteristic rank \(1\).} Let \(A\) be a rank-one valuation ring of mixed
characteristic \((0,2)\) over \(R_0\) whose fraction field \(K\) and residue field \(k\) have
transcendence degrees at most \(t\) over \(K_0\) and \(\F_2\), respectively. The closed
immersion \(i:\Spec k\hookrightarrow\Spec A\) has quasi-compact open complement
\(j:\Spec K=D(2)\hookrightarrow\Spec A\), so the localization theorem applies. Applied to
\(G^n M_A\), the open--closed gluing pullback square (whose bottom-right term is
\(i_*i^*j_*G^n M_K\simeq i_* G^n i^* j_* M_K\), using invertibility of \(G\)) yields an exact
sequence with \(s=a-b\) and \(N=n-b\):
\[
 [S^{s+1,0},G^N i^*j_* M_K]\ \longrightarrow\
 \pi_0 F_n^{a,b}(A)\ \longrightarrow\
 \pi_0 F_n^{a,b}(K)\oplus\pi_0 F_n^{a,b}(k).
\]
For \(n\) sufficiently large in terms of \(a,b,t\), Theorem~\ref{thm:link} gives the
vanishing of the left-hand group and the field estimates give the vanishing of the right-hand
groups, so \(\pi_0 F_n^{a,b}(A)=0\). This holds for an arbitrary rank-one value group, and
\(A\) itself need not be henselian (the henselizations in Subsections~\ref{sec:connective}
and~\ref{sec:specialization} are applied only to the auxiliary schemes and pairs).

\emph{Equicharacteristic valuation rings.} Let \(R\) be an equicharacteristic valuation ring
over \(R_0\) with \(\trdeg(\Frac R/k_*)\le t\), where \(k_*=\F_2\) in characteristic \(2\)
and \(k_*=K_0=R_0[1/2]\) in characteristic \(0\) (since \(2\) is invertible in \(R\) in
equicharacteristic \(0\)). For every finitely generated \(k_*\)-subalgebra \(B\subset R\),
resolve the reduced integral scheme \(\Spec B\) along its singular locus (using
Hypothesis~\ref{hyp:res} in characteristic \(2\)): \(\Spec B\) is excellent, its singular
locus is closed and nowhere dense because \(k_*\) is perfect, and every
positive-characteristic residue field is finitely generated over \(\F_2\), hence \(F\)-finite.
By the valuative criterion of properness, the \(\Frac R\)-point of the birational resolution
extends to an \(R\)-point, whose image is contained in any affine open \(\Spec B'\) around
its center. This gives a factorization \(B\to B'\to R\) through a smooth \(k_*\)-algebra
\(B'\) of dimension at most \(t\) (regular schemes of finite type over a perfect field are
smooth).

For any smooth affine \(k_*\)-scheme \(W\) of dimension at most \(t\), a Nisnevich stalk of
\(W\) is computed on a henselian local essentially smooth \(k_*\)-scheme \(X\), whose
function field is algebraic over the function field of a component of \(W\) and hence has
transcendence degree at most \(t\) over \(k_*\). Applying \cite[Prop.~3.6]{BK} over \(k_*\)
to \(\Omega^\infty\Sigma^{-i}F_n^{a,b}\) injects \(\pi_i F_n^{a,b}(X)\) into its value on the
function field of \(X\). The field estimates in bidegrees \((a+i,b)\) for \(0\le i\le t\)
therefore annihilate all Nisnevich stalks of \(\pi_i F_n^{a,b}\) for a single uniform lower
bound on \(n\). Since \(W\) has Nisnevich cohomological dimension at most \(t\), the
Nisnevich descent spectral sequence gives \(\pi_0 F_n^{a,b}(W)=0\). By finitarity, any class
in \(\pi_0 F_n^{a,b}(R)\) descends to some finitely generated \(B\subset R\), hence vanishes
upon pullback to \(B'\) and therefore in \(R\).

\emph{Induction on rank \(r>1\).} Let \(R\) be a valuation ring of finite rank \(r>1\) over
\(R_0\). Choosing any intermediate prime ideal \((0)\subsetneq\mathfrak p\subsetneq\mathfrak m_R\)
expresses \(R\) as the Milnor pullback of \(R_{\mathfrak p}\) and \(R/\mathfrak p\) over
\(\kappa(\mathfrak p)\). Both \(R_{\mathfrak p}\) and \(R/\mathfrak p\) are valuation rings
of strictly smaller rank, and their prime residue fields are a subset of those of \(R\).
Integral Milnor excision yields an exact sequence involving \(\pi_0 F_n^{a,b}\) of the two
smaller-rank valuation rings and
\(\pi_1 F_n^{a,b}(\kappa(\mathfrak p))=\pi_0 F_n^{a+1,b}(\kappa(\mathfrak p))\). Induction on
\(r\) completes the proof.
\end{proof}

\subsection{Finite-stage vanishing on arithmetic models}

\begin{proposition}\label{prop:ft}
Fix \(a,b\in\Z\) and \(d\ge0\), and assume Hypothesis~\ref{hyp:res} in characteristic \(2\).
Then \(\pi_0 F_n^{a,b}(X)=0\) for all sufficiently large \(n\), uniformly over all separated
finite-type \(R_0\)-schemes \(X\) of dimension at most \(d\).
\end{proposition}

\begin{proof}
We first show that for an integral separated finite-type \(R_0\)-scheme \(X\) of dimension at
most \(d\), there is a uniform bound on \(n\) such that every class in \(\pi_0 F_n^{a,b}(X)\)
vanishes upon pullback to some integral proper modification \(X'\to X\). Form the Zariski
sheaf of spectra \(\mathrm{cl}_{\mathrm{rh}}F_n^{a,b}\) on the Riemann--Zariski space
\(\RZ(X)\) \cite[\S\S2.2--2.4, Prop.~2.4.3 and proof of Thm.~2.4.15]{EHIKcdh}. Its global
sections are the filtered colimit of \(F_n^{a,b}(X')\) over proper birational modifications
\(X'\to X\), and its stalk at a valuation \(v\in\RZ(X)\) is \(F_n^{a,b}(\mathcal O_v)\),
since \(\mathcal O_v\) is the filtered union of the local rings at the centers of \(v\) on
proper modifications; for spectra, these formulas follow levelwise from the space-level
statements and the fact that filtered colimits preserve finite limits.

Every valuation ring \(\mathcal O_v\) with center on \(X\) has rank at most \(d\), since the
valuative dimension of a Noetherian scheme equals its Krull dimension. The function field
\(K(X)\) has transcendence degree at most \(d\) over \(K_0\) when \(X\) is horizontal
(dominant over \(R_0\), by passing to the generic fiber \(X_{K_0}\)) and over \(\F_2\) when
\(X\) is vertical (supported over a closed point of \(R_0\)). For any prime ideal
\(\mathfrak p\) of \(\mathcal O_v\), the restriction of the coarsening
\((\mathcal O_v)_{\mathfrak p}\) to the ground field is either trivial or the valuation at a prime of \(K_0\) above \(2\).
In the latter case the residue field is \(\F_2\), since \(2\) splits in \(K_0\).
The valuation transcendence inequality bounds the transcendence degree of
\(\kappa(\mathfrak p)\) over the residue field of the restricted valuation by
the transcendence degree of \(K(X)\) over the ground field. Thus the bound \(d\)
works at every prime. Lemma~\ref{lem:val} applied
in bidegrees \((a+i,b)\) for \(0\le i\le d\) therefore implies the vanishing of the stalks
\(\pi_i F_n^{a,b}(\mathcal O_v)\) above a bound depending only on \(a,b,d\).
Since \(\RZ(X)\) has homotopy dimension at most \(d\), the Zariski descent spectral sequence
gives \(\colim_{X'\to X}\pi_0 F_n^{a,b}(X')=0\), establishing the claim.

We now prove the proposition by induction on \(d\) simultaneously for all bidegrees
\((a,b)\). At each step, replace \(X\) by \(X_{\red}\): the localization theorem for a closed
immersion with empty open complement identifies \(\SH(X)\simeq\SH(X_{\red})\). When \(d=0\),
\(X_{\red}\) is a finite disjoint union of spectra of fields, so the rank-\(0\) case of
Lemma~\ref{lem:val} applies. For \(d>0\) and \(X\) integral, given a class
\(\alpha\in\pi_0 F_n^{a,b}(X)\) vanishing on a proper birational modification \(X'\to X\),
choose a nowhere dense closed subscheme \(Z\subset X\) outside which \(X'\to X\) is an
isomorphism, and set \(E=X'\times_X Z\). Both \(Z\) and \(E\) have dimension strictly less
than \(d\) \cite[Prop.~2.3.2]{EHIKcdh}. By the induction hypothesis in bidegrees \((a,b)\)
and \((a+1,b)\), there is a uniform bound on \(n\) forcing \(\pi_0 F_n^{a,b}(Z)=0\) and
\(\pi_1 F_n^{a,b}(E)=0\). The cdh abstract blowup square then yields an injection
\(\pi_0 F_n^{a,b}(X)\hookrightarrow\pi_0 F_n^{a,b}(X')\), so \(\alpha=0\). For reducible
\(X_{\red}\), apply the same abstract blowup sequence to the finite morphism from the
disjoint union of its irreducible components, with center \(Z\) given by the union of their
pairwise intersections (outside which the components are disjoint). Both \(Z\) and its
preimage have dimension strictly less than \(d\), completing the induction.
\end{proof}

\subsection{Vanishing of the inverse tower}

\begin{theorem}\label{thm:tower}
Assume the characteristic-\(2\) case of Hypothesis~\ref{hyp:res}. For every separated
finite-type \(S\)-scheme \(Y\), the Moore spectrum \(M_Y\) is \(\eta\)-complete. Equivalently,
\[
 V_Y=V(M_Y)\simeq\lim_{n\ge1}G^n M_Y=0
 \qquad\text{in }\SH(Y),
\]
where the transition maps are induced by \(\eta:G\to\one\).
\end{theorem}

\begin{proof}
To check \(V_Y=0\), it suffices to test maps out of compact generators
\(\Sigma^{a,b}\Sigma^\infty_+ W\) for smooth affine \(W\to Y\). By smooth adjunction,
\(\Map_{\SH(Y)}(\Sigma^{a,b}\Sigma^\infty_+ W,V_Y)\simeq\lim_n F_n^{a,b}(W)\). When \(Y\) is
separated of finite type over \(R_0\), each smooth affine \(W\to Y\) is separated of finite
type over \(R_0\), so Proposition~\ref{prop:ft} in bidegrees \((a,b)\) and \((a+1,b)\) gives
\[
 \lim_n\pi_0 F_n^{a,b}(W)=0,\qquad
 \lim\nolimits^1_n\pi_1 F_n^{a,b}(W)=0.
\]
The Milnor exact sequence kills \(\pi_0\) of the mapping spectrum. Varying \(a\)
kills every homotopy group, so generation gives \(V_Y=0\). The dimension bound
is chosen separately for each smooth affine \(W\). Only finite stages were evaluated
at valuation rings.

Over \(\Q\), the mod-\(2\) Moore spectrum \(M_{\Q}\) is \(\eta\)-complete by
\cite[Thm.~5.1]{BHeta} (since \(\vcd_2\Q=\cd_2\Q(i)\le2\)), meaning \(V_{\Q}=0\). For any
smooth \(\Q\)-scheme \(T\), pullback along \(T\to\Spec\Q\) admits a left adjoint and
therefore preserves limits, so \(V_T=0\). For a general (possibly singular) separated
finite-type \(\Q\)-scheme \(T\), fix \(a,b\) and consider the presheaf
\(T\mapsto\lim_n F_n^{a,b}(T)\). It vanishes on smooth \(\Q\)-schemes, is nil-invariant, and
sends abstract blowup squares to pullback squares of spectra (since limits commute with
pullbacks). Resolving each reduced irreducible component in characteristic \(0\) and
inducting on dimension (using the component blowup square for reducible schemes) shows
\(\lim_n F_n^{a,b}(T)=0\) for all separated finite-type \(\Q\)-schemes \(T\); testing on
smooth affine generators yields \(V_T=0\).

Finally, for any separated finite-type \(S\)-scheme \(Y\), pullback along the \'etale (hence
smooth) Nisnevich cover \(\{Y_{R_0}\to Y,\;Y_{\Q}\to Y\}\) preserves limits and is jointly
conservative. Thus \(V_Y=0\).
\end{proof}

\subsection{Proof of integral sphere purity}\label{sec:sphere-proof}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
Let \(S=\Spec\Z_{(2)}\), and consider a regular closed pair \(i:Z\hookrightarrow X\)
with \(X\) separated and of finite type over \(S\). The closed subscheme \(Z\)
is also separated and of finite type over \(S\). Theorem~\ref{thm:tower}
therefore gives \(V_X=V_Z=0\). The cofiber sequence \eqref{eq:vt} gives
\(i^\triangle M_X=0\). By Proposition~\ref{prop:eta}, this is \(C_i/2=0\),
so multiplication by \(2\) on \(C_i\) is an equivalence. It follows that
\(C_i\simeq C_i[1/2]=0\). Thus the canonical integral sphere purity map is
an equivalence on these models.

For a regular local pair essentially of finite type over \(S\), spread the ideal
of the immersion to an affine finite-type model. The ambient scheme and its
closed subscheme are regular at the specified point. Their regular loci are open
by excellence, so after shrinking the ambient scheme around the point we have a
regular closed pair of finite type over \(S\). Passage to the local pair preserves
the canonical purity equivalence by pro-\'etale base change \cite[Prop.~B.12]{DFJK}. Lemma~\ref{lem:approx} then
gives purity on every regular local pair of mixed characteristic \((0,2)\) by
transverse approximation of the pair and its purity map.

At a point of a general regular Noetherian closed pair, the corresponding
local pair is now pure in mixed characteristic \((0,2)\), is pure at odd residue
characteristic in mixed characteristic by Proposition~\ref{prop:eta}, and is
pure in equal characteristic by \cite[Thm.~C.1]{DFJK}. The localized cofiber
is the cofiber of the canonical map for the local pair. Conservativity of
pullback to residue fields gives \(C_i=0\) on all of \(Z\)
\cite[Lem.~2.15]{Jin}.
\end{proof}

The tensor formula for the purity map now gives \(i^\triangle E_X=0\) for
every cellular absolute coefficient \(E\). In particular, let \(Y\) be a
regular flat finite-type \(S\)-scheme whose reduced special fiber is a strict
normal-crossings divisor. For each irreducible component \(D\) of this divisor,
write \(i_D:D\hookrightarrow Y\). Its normal bundle is a line bundle, and for
\(E=(\one/2)[\eta^{-1}]\) the canonical map
\[
 \Th_D(-N_{D/Y})\otimes E_D\longrightarrow i_D^!E_Y
\]
is an equivalence on the entire component, including its intersections with
the other components.

\appendix
\section{A second proof by deformation to the normal cone}\label{app:second}
The proof below replaces the coniveau argument in Subsection~\ref{sec:coniveau}. We first
represent a supported class on a single modification and identify its pullback to a
resolution. Deformation to the normal cone then gives the high-degree vanishing required
by Proposition~\ref{prop:criterion}.

\subsection{Cohomology with support on proper modifications}\label{sec:finite}
Fix a prime \(p\) and put \(S=\Spec\Z_{(p)}\). Let \(W=\Spec R\) be a
regular local scheme of positive dimension \(d\), flat and essentially
of finite type over \(S\), with closed point \(w=\Spec k\) of characteristic \(p\). Put
\(U=W\setminus\{w\}\). For a finitely presented \(W\)-scheme \(X\) let
\(X_U=X\times_W U\), \(X_w=X\times_W w\), and set
\[
 \mathcal P_j(X)=\fib\!\left(R\Gamma(X,\F_p(j))\longrightarrow
               R\Gamma(X_U,\F_p(j))\oplus R\Gamma(X_w,\F_p(j))\right).
\]
Thus \(\mathcal P_j(X)\) parametrizes cohomology classes on \(X\) together with
trivializations over \(X_U\) and over \(X_w\). Forgetting the trivialization over \(X_w\)
gives a fiber sequence
\begin{equation}\label{eq:relative}
 \mathcal P_j(X)\longrightarrow R\Gamma_{X_w}(X,\F_p(j))\longrightarrow R\Gamma(X_w,\F_p(j)).
\end{equation}

By \eqref{eq:syntomic} and the finitarity stated there, \(\F_p(j)\) is a finitary
cdh sheaf. The base changes \(X\mapsto X_U\) and
\(X\mapsto X_w\) preserve cdh covers, and \(U\) is quasi-compact, so \(\mathcal P_j\) is a
finitary cdh sheaf as well.

Now let \(b:B\to W\) be a proper modification, with \(B\) integral, that is an
isomorphism over \(U\). Descent for the abstract blowup square of \(b\) identifies
\(\fib(R\Gamma(W,\F_p(j))\to R\Gamma(w,\F_p(j)))\) with
\(\fib(R\Gamma(B,\F_p(j))\to R\Gamma(B_w,\F_p(j)))\).
Taking fibers of the restriction maps to \(R\Gamma(U,\F_p(j))\), we see that
\(b^*:\mathcal P_j(W)\to\mathcal P_j(B)\) is an equivalence. Finally,
\(R\Gamma(w,\F_p(j))\) is concentrated in degree \(j\), so for \(a\ge j+2\) the sequence
\eqref{eq:relative} for \(X=W\) shows that every \(\alpha\in H^{a,j}_w(W;\F_p)\) has a
unique lift \(\wt\alpha\in H^a(\mathcal P_j(W))\).

\begin{lemma}\label{lem:colimit}
Let \(j\ge0\). For a modification \(B\) as above, let \(\mathcal C_B\) be the complex of
sheaves on the Zariski site \(B_{\Zar}\) given by \(O\mapsto \mathcal P_j(O)[j+1]\). Then
\(\mathcal C_B\) has no cohomology sheaves in negative degrees, and the morphisms
\(\tau_{\le0}\mathcal C_B=\mathcal H^0(\mathcal C_B)[0]\to \mathcal C_B\) induce an
isomorphism
\begin{equation}\label{eq:colim}
 \colim_{B} H^r_{\Zar}(B,\HH^0(\mathcal C_B))
       \longrightarrow H^{j+1+r}(\mathcal P_j(W)),\qquad r\ge0 .
\end{equation}
The colimit is over all modifications \(B\) as above, ordered by domination.
\end{lemma}
\begin{proof}
The proof has three steps, following \cite{Models}. We evaluate \(\mathcal P_j\) on
henselian valuation rings, deduce that for the cdh topology it is a single sheaf placed in
degree \(j+1\), and then pass to the relative Riemann--Zariski space.

\emph{Step 1: valuation rings.} Let \(V\) be a henselian valuation ring of finite rank
with a map \(\Spec V\to W\). If the map factors through \(U\) or through \(w\), then
\(\mathcal P_j(V)=0\). Otherwise \(\mathfrak m_RV=tV\) for a nonzero nonunit \(t\in V\).
Set \(P=\bigcap_{n\ge1}t^nV\) and \(Q=\sqrt{tV}\). These are prime ideals. The ideal \(P\)
is the largest prime not containing \(t\), so \(V[1/t]=V_P\), and \(Q\) is the smallest
prime containing \(t\), so there is no prime strictly between \(P\) and \(Q\). Hence
\(D=(V/P)_{Q/P}\) is a henselian valuation ring of rank one. Apply Milnor
excision \cite[Thm.~7.21]{BEM}, \cite[Cor.~3.7]{Chen} to
\[
 V=V_P\times_{\kappa(P)}(V/P),\qquad
 V/P=D\times_{\kappa(Q)}(V/Q),
\]
where the maps \(V_P\to\kappa(P)\) and \(D\to\kappa(Q)\) are surjective. The closed fiber
of \(\Spec V\) is \(\Spec V/tV\). Since \(\F_p(j)\) is insensitive to nilpotents, its
complex agrees with that of \(\Spec(V/Q)\). Combining these identifications gives
\begin{equation}\label{eq:valuation}
 \mathcal P_j(V)\simeq\fib\!\left(R\Gamma(D,\F_p(j))\longrightarrow
                     R\Gamma(\Frac D,\F_p(j))\oplus R\Gamma(\kappa(D),\F_p(j))\right).
\end{equation}
We claim that \eqref{eq:valuation} is concentrated in degree \(j+1\). All three complexes
on the right vanish above degree \(j\), and \(R\Gamma(\kappa(D),\F_p(j))\) is concentrated
in degree \(j\), because the residue field of \(D\) has characteristic \(p\) (note that
\(p\in tV\)). So it suffices to show that the restriction map
\(R\Gamma(D,\F_p(j))\to R\Gamma(\Frac D,\F_p(j))\) is an isomorphism on cohomology in
degrees below \(j\) and injective in degree \(j\).

Suppose first that \(D\) has mixed characteristic. Then \(D[1/p]=\Frac D\), because \(D\)
has rank one. The condition \(\mathrm{Val}(\Z,p,j)\) of \cite[\S8.1, (8.1)]{BEM} says
precisely that the cofiber of the map from the mod-\(p\) syntomic cohomology of \(D\) to
the \'etale cohomology of \(D[1/p]\) with coefficients in \(\mu_p^{\otimes j}\) lies in
\(D^{\ge j}\). So this map is an isomorphism in degrees below \(j\) and injective in
degree \(j\). By \eqref{eq:syntomic}, the motivic complexes of \(D\) and of \(\Frac D\) are
the truncations in degrees \(\le j\) of the corresponding syntomic complexes; no
sheafification is needed, because every cdh cover of the spectrum of a henselian valuation
ring has a section. The restriction map on motivic cohomology therefore has the same
property. Note that this uses \(\mathrm{Val}(\Z,p,j)\) in full generality: for valuation
rings that need not be discrete, for finite residue fields, and for \(p=2\).

Suppose now that \(D\) has equal characteristic \(p\). Then all three complexes are
concentrated in degree \(j\), where they are given by logarithmic differential forms
\cite[Cor.~7.19]{BEM}, and logarithmic forms on a valuation ring embed into those on its
fraction field, as in the proof of \cite[Thm.~4.2]{Chen}. Finally, for \(j=0\) the three
terms are copies of \(\F_p\) in degree \(0\) and the restriction map is the diagonal. This
proves the claim.

\emph{Step 2: the cdh topology.} Consider the cdh sheafifications
\(\mathcal H^q(\mathcal P_j)\) of the cohomology presheaves of \(\mathcal P_j\). They are
finitary. On a henselian valuation ring \(V\) they take the value
\(H^q(\mathcal P_j(V))\), because every cdh cover of \(\Spec V\) has a section and
filtered colimits are exact. By Step~1 these values vanish for \(q\ne j+1\) when \(V\) has
finite rank. The criterion of \cite[Prop.~2.22]{BEM}, which tests finitary cdh sheaves on
henselian valuation rings of finite rank, therefore gives \(\mathcal H^q(\mathcal P_j)=0\)
for \(q\ne j+1\). By the hyperdescent for schemes of finite valuative dimension used in
the proof of \cite[Prop.~2.22(1)]{BEM}, on each scheme of finite type over \(W\) the
complex \(\mathcal P_j\) is identified with \(\mathcal H^{j+1}(\mathcal P_j)[-j-1]\).
In particular its sections over any Zariski open subset have cohomology only in degrees
\(\ge j+1\), so \(\mathcal C_B\in D^{\ge0}\) for every \(B\).

\emph{Step 3: the Riemann--Zariski space.} Let
\(\mathfrak X=\RZ_U(W)=\varprojlim_B B\), with projections \(p_B:\mathfrak X\to B\).
Projective \(U\)-admissible blowups are cofinal in this system \cite[Tag 081T]{Stacks}.
Let \(C=\colim_B p_B^{-1}\mathcal C_B\), a complex of sheaves on \(\mathfrak X\). We show
that its cohomology sheaves \(\HH^sC\) vanish for \(s\ne0\), by computing stalks. Over
\(U\) the complex \(C\) is zero. At a point of \(\mathfrak X\) lying over \(w\), the local
ring has the form \(A=B_0\times_K V\), where \(B_0=\mathcal O_{U,u}\) for a point
\(u\in U\), \(K=\kappa(u)\), and \(V\) is a valuation ring of \(K\)
\cite[Cor.~3.5.2]{Temkin}. Since the blowup of \(w\) is among our modifications, the ideal
\(\mathfrak m_RA\) is principal. Choose a generator \(t\); it is a unit at \(u\). As in
the proof of Proposition~\ref{prop:cover}, the minimality in Temkin's description makes
\(\Spec K\to U\times_W\Spec V=\Spec V[1/t]\) a closed immersion whose image contains the
generic point, so \(V[1/t]=K\). Thus \(A[1/t]=B_0\), and \(\ker(B_0\to K)\) is divisible
by \(t\) inside \(A\). Milnor excision for \(A=B_0\times_KV\), together with
insensitivity to nilpotents on the closed fiber, gives
\(\mathcal P_j(A)\simeq \mathcal P_j(V)\).

The Milnor squares of Step~1 do not require \(V\) to be henselian, so
\eqref{eq:valuation} holds for this \(V\), now with \(P=0\) and \(D=V_{\sqrt{tV}}\) of
rank one. This \(D\) need not be henselian. However, by Nisnevich excision at its closed
point, the right-hand side of \eqref{eq:valuation} does not change when \(D\) is replaced
by its henselization \(D^h\), which has the same residue field. The claim of Step~1
therefore shows that \(\mathcal P_j(A)\) is concentrated in degree \(j+1\). Since
\(\mathcal P_j\) is finitary and \(A\) is the filtered union of the local rings at the
centers of the point on the modifications \(B\), the stalk of \(C\) at the point is
\(\mathcal P_j(A)[j+1]\). Hence \(\HH^s C=0\) for \(s\ne0\).

\emph{Conclusion.} The schemes \(B\) form an inverse system of spectral spaces with
quasi-compact transition maps, so sheaf cohomology commutes with the limit
\cite[Tag 0A37]{Stacks}:
\[
 \colim_B H^r_{\Zar}(B,\HH^s(\mathcal C_B))=H^r(\mathfrak X,\HH^s C).
\]
By Step~3 the right-hand side vanishes for \(s\ne0\). Now consider the hypercohomology
spectral sequences of the complexes \(\mathcal C_B\), which start from the groups
\(H^r_{\Zar}(B,\HH^s(\mathcal C_B))\). They lie in the first quadrant because
\(\mathcal C_B\in D^{\ge0}\), so in each total degree the filtration is finite and each
term stabilizes after finitely many pages. Filtered colimits are exact, so the colimit
over \(B\) is again a convergent spectral sequence, in which all terms with \(s\ne0\)
vanish. Its edge map from the row \(s=0\), which is induced by
\(\HH^0(\mathcal C_B)[0]\to \mathcal C_B\), is therefore an isomorphism onto the abutment.
By the equivalence \(b^*:\mathcal P_j(W)\simeq\mathcal P_j(B)\), the abutment is
\(H^{j+1+r}(\mathcal P_j(W))\) for every \(B\). This proves \eqref{eq:colim}.
\end{proof}

The description \eqref{eq:colim} strengthens Proposition~\ref{prop:cover} to a Zariski
cover. For \(a>j+1\), a supported class lifts uniquely to \(H^a(\mathcal P_j(W))\),
and the corresponding class on one modification has positive Zariski cohomological degree
\(a-j-1\). A positive-degree cohomology class of an abelian sheaf vanishes Zariski
locally, since the sheafification of \(O\mapsto H^r(O,\mathcal F)\) is zero for \(r>0\).
Pullback and forgetting the closed-fiber trivialization give the asserted local
vanishing of the original class.

\begin{lemma}\label{lem:low}
If \(d>0\), then \(H^{a,j}_w(W;\F_p)=0\) for \(j\ge0\), \(a\le j\).
\end{lemma}
\begin{proof}
By Step~2 of the proof of Lemma~\ref{lem:colimit}, \(\mathcal P_j(W)\) has cohomology only
in degrees \(\ge j+1\). The sequence \eqref{eq:relative} therefore gives
\(H^{a,j}_w(W;\F_p)=0\) for \(a<j\) and an injection
\(H^{j,j}_w(W;\F_p)\to H^{j,j}(k;\F_p)\), induced by restriction to \(w\).
Let \(R_1\) be the quotient of \(R\) by \(d-1\) members of a regular system of
parameters. It is a discrete valuation ring with residue field \(k\). By functoriality of
cohomology with support, the injection factors through
\(H^{j,j}_w(\Spec R_1;\F_p)\). Purity at the closed point of \(\Spec R_1\) identifies
this group with \(H^{j-2,j-1}(k;\F_p)\), which is zero. This includes the case \(j=0\).
\end{proof}

\begin{lemma}[Pullback under a resolution of a modification]\label{lem:pull}
Assume Hypothesis~\ref{hyp:res} and let \(a\ge j+2\). Let
\(\alpha\in H^{a,j}_w(W;\F_p)\), and represent its lift \(\wt\alpha\) via
\eqref{eq:colim} by a class \(\beta_B\in H_{\Zar}^{a-j-1}(B,\HH^0(\mathcal C_B))\) on
some modification \(B\). Let \(g:Y\to B\) be a resolution of the pair
\((B,(B_w)_{\red})\) as in Hypothesis~\ref{hyp:res}, and write \(h:Y\to W\) for the
composite and \(i:T=(Y_w)_{\red}\hookrightarrow Y\) for the reduced closed fiber.
Then the image of \(g^*\beta_B\) in \(H^{a,j}_T(Y;\F_p)\) is the pullback \(h^*\alpha\)
on cohomology with support. Moreover, if \(\mathcal S_j\) denotes the complex of
Nisnevich sheaves on \(T\) that computes the cohomology of \(Y\) with support in \(T\),
then \(h^*\alpha\) lies in the image of the hypercohomology of the truncation
\(\tau_{\le j+1}\mathcal S_j\); see \eqref{eq:image}.
\end{lemma}
\begin{proof}
Since projective \(U\)-admissible blowups are cofinal, we may assume that \(B\) is one.
As in the proof of Theorem~\ref{thm:point}, \(B\) is integral and excellent, the closed
subset \((B_w)_{\red}\) is nowhere dense with regular complement \(U\), and the residue
fields at its points are \(F\)-finite. So Hypothesis~\ref{hyp:res} applies to the scheme
\(B\) on which \(\beta_B\) is defined.

On the small Nisnevich site of \(T\) let \(\mathcal S_j\) denote the complex of sections
of \(i^!H_Y(j)\), so that \(\mathbb H^a(T,\mathcal S_j)=H^{a,j}_T(Y;\F_p)\). We construct
a natural map of complexes of sheaves on \(Y_{\Nis}\),
\[
       g^{-1}\HH^0(\mathcal C_B)[-j-1]\longrightarrow i_*\mathcal S_j ,
\]
where \(g^{-1}\) is the exact inverse image functor for the morphism of sites
\(Y_{\Nis}\to B_{\Zar}\). For a Zariski open \(O\subset B\), pullback to \(g^{-1}O\), and
further to schemes \'etale over it, is compatible with the trivializations over \(U\) and
over \(w\), and so maps \(\mathcal P_j(O)\) to \(\mathcal P_j\) of these schemes. By
adjunction this gives a map \(g^{-1}\mathcal C_B[-j-1]\to \mathcal P_j|_{Y_{\Nis}}\).
Precompose it with
\(g^{-1}\mathcal H^0(\mathcal C_B)[-j-1]\to g^{-1}\mathcal C_B[-j-1]\), and compose with
the first arrow of \eqref{eq:relative}, whose target is the complex of cohomology with
support in the closed fiber. As a complex of sheaves on \(Y_{\Nis}\), this target is
\(i_*\mathcal S_j\). The functor \(i_*\) is exact on small Nisnevich sites, as one sees on
henselian stalks, so it commutes with truncation. Since the source is a sheaf placed in
degree \(j+1\), the map factors through \(i_*\tau_{\le j+1}\mathcal S_j\).

It remains to see that this map sends \(g^*\beta_B\) to \(h^*\alpha\). Write
\(\rho_B,\rho_Y\) for the maps on cohomology induced by the inclusion of the truncation
\(\tau_{\le0}\) on \(B\) and on \(Y\), and
\(\epsilon_X:\mathcal P_j(X)\to R\Gamma_{X_w}(X,\F_p(j))\) for the first arrow of
\eqref{eq:relative}. Here \(\mathcal C_Y\) is the restriction of \(\mathcal P_j[j+1]\) to
the small Nisnevich site of \(Y\), which lies in \(D^{\ge0}\) by the argument given for
\(\mathcal C_B\), and \(g^*\beta_B\) is formed using the natural map
\(g^{-1}\mathcal H^0(\mathcal C_B)\to\mathcal H^0(\mathcal C_Y)\) on \(Y_{\Nis}\).
Naturality of the fiber sequences \eqref{eq:relative} gives
\[
 \epsilon_Y\!\left(\rho_Y(g^*\beta_B)\right)
    =g^*\epsilon_B\!\left(\rho_B(\beta_B)\right)=h^*\alpha .
\]
It follows that
\begin{equation}\label{eq:image}
 h^*\alpha\in\operatorname{im}\!\left(
 \mathbb H^a(T,\tau_{\le j+1}\mathcal S_j)\longrightarrow H^{a,j}_T(Y;\F_p)\right).
\end{equation}
\end{proof}

\subsection{Vanishing in high degrees}\label{sec:normal-crossings}
We prove that the kernel in \eqref{eq:capker} vanishes for \(a>j+2\), by induction on
\(d\). We assume that \(H\) is pure on all regular closed pairs \(Z\hookrightarrow X\)
essentially of finite type over \(S=\Spec\Z_{(p)}\) such that the local rings of \(X\) at
the points of \(Z\) have dimension less than \(d\). Once purity is proved at the closed
points of regular local schemes of dimension \(d\), the argument of
Corollary~\ref{cor:pairs} extends it to all pairs with local rings of dimension \(d\), so
the induction continues.

The strategy is as follows. For a regular local scheme of dimension \(d+m\),
Proposition~\ref{prop:snc} proves that the cohomology with support at the closed point
vanishes in degrees \(a'>\max(2j,j+m+2)\). For \(m=0\) the term \(2j\) makes this bound
too weak. Lemma~\ref{lem:deformation} shows, by deformation to the normal cone, that a
nonzero class of degree \(a\) in the cofiber \(C_{w/W}(j)\) produces one of degree
\(a+m\) on a regular local scheme of dimension \(d+m\). Taking \(m\) large makes the term
\(2j\) harmless.

\subsubsection{A bound on truncated cohomology of the divisor}
\begin{proposition}\label{prop:snc}
Assume the induction hypothesis in dimensions less than \(d\). In this proposition, let
\(W\) be a regular local scheme of mixed characteristic \((0,p)\), flat and essentially of
finite type over \(S\), of dimension \(N=d+m\) with \(m\ge0\), and with closed point
\(w=\Spec k\). If \(0\le j<N\), then
\begin{equation}\label{eq:weak}
 H^{a',j}_w(W;\F_p)=0\qquad\text{for } a'>\max(2j,j+m+2).
\end{equation}
\end{proposition}
\begin{proof}
Let \(\alpha\in H^{a',j}_w(W;\F_p)\) with \(a'\) in the stated range. Since
\(a'\ge j+2\), Lemma~\ref{lem:pull} applies, with \(N\) in place of \(d\), and gives a
projective birational morphism \(h:Y\to W\) with \(Y\) regular such that
\(i:T=(Y_w)_{\red}\hookrightarrow Y\) is a strict normal-crossings divisor. Write
\(b:T\to w\) for the structure map and, as in that lemma, \(\mathcal S_j\) for the complex
on \(T_{\Nis}\) of sections of \(i^!H_Y(j)\). By \eqref{eq:image}, \(h^*\alpha\) lies in
the image of \(\mathbb H^{a'}(T,\tau_{\le j+1}\mathcal S_j)\). We show that this group
vanishes, by comparing \(\mathcal S_j\) with a second complex \(\mathcal D_j\) that can be
computed.

Let \(\mathcal D_j\) be the complex of sections of \(b^!H_w(j-N)[-2N]\) on
\(T_{\Nis}\). We construct a morphism \(\mathcal S_j\to\mathcal D_j\). Choose a regular
closed immersion \(W\hookrightarrow P\) of codimension \(c\), where \(P\) is the local
scheme of a smooth \(S\)-scheme at the image of \(w\). Such an immersion is obtained by
presenting an affine model of \(W\) as a quotient of a polynomial algebra over
\(\Z_{(p)}\) and localizing. The closed point \(w\hookrightarrow P\) is pure for \(H\).
Indeed, the special fiber of \(P\) is essentially smooth over \(\F_p\), so \(w\) is pure
in it by purity in equal characteristic, and the inclusion of the special fiber is pure
because it is obtained, by smooth pullback and localization, from the closed point of
\(\Spec\Z_{(p)}\), which is pure. Next, the composite \(v:Y\to W\hookrightarrow P\) is a
projective morphism of regular schemes, so a closed embedding of \(Y\) in a projective
space over \(P\) is a regular immersion, and \(v\) is smoothable lci of virtual relative
dimension \(-c\). Its fundamental class and the orientation give a map
\(H_Y\to v^!H_P(c)[2c]\). Applying \(i^!\), composing extraordinary pullbacks along
\(T\to Y\to P\) and \(T\to w\to P\), and using purity of \(w\hookrightarrow P\), which has
codimension \(N+c\), we obtain \(\mathcal S_j\to\mathcal D_j\). As in Section~\ref{sec:support},
constructions on local schemes are obtained by restriction from finite-type models.

We first compute \(\mathcal D_j\). Write \(T_\lambda\) for the irreducible components of
\(T\), and for a set \(I\) of \(l\ge1\) indices let
\(i_I:T_I=\bigcap_{\lambda\in I}T_\lambda\to T\) be the inclusion.
A nonempty \(T_I\) is regular of pure dimension \(N-l\) over \(k\)
by the dimension formula. Its structure map \(T_I\to w\) is pure for \(H\): source and
target are regular of characteristic \(p\), so after factoring the map locally into a
regular immersion followed by a smooth map, this follows from purity in equal
characteristic. (The field \(k\) need not be perfect for this.) The Mayer--Vietoris
sequences for cohomology with support in a union of closed subsets therefore give a
finite filtration of \(\mathcal D_j\) with graded pieces
\[
 i_{I*}\,\F_p(j-l)|_{T_I}[-2l][l-1].
\]
The shift \([l-1]\) arises as in the proof of Lemma~\ref{lem:concentration}. The pieces
with \(l>j\) vanish. For \(l\le j\), the piece is the direct image of the sheaf
\(\Omega^{j-l}_{T_I,\log}\) of logarithmic differential forms, placed in cohomological
degree \((j-l)+2l-(l-1)=j+1\). (In positive weight this sheaf is generated by products of
forms \(d\log u\), where \(u\) is a local unit.) On a regular scheme essentially smooth
over \(\F_p\), such as \(T_I\), the sheaf of logarithmic forms of weight \(j-l\) has a
Gersten resolution. Its term in codimension \(b\) is a sum of direct images, from the
points of codimension \(b\), of the logarithmic forms of weight \(j-l-b\) of their residue
fields. These terms are acyclic for Nisnevich cohomology, and they vanish for \(b>j-l\).
This is the logarithmic Gersten theorem \cite{GL}, together with the comparison in
characteristic \(p\) of \cite{BEM}. So \(\Omega^{j-l}_{T_I,\log}\) has Nisnevich
cohomology only in degrees \(\le j-l\le j-1\). Consequently \(\mathcal D_j\) is a single
sheaf placed in degree \(j+1\) (and it is zero if \(j=0\)), and
\begin{equation}\label{eq:dual-bound}
                  \mathbb H^{a'}(T,\mathcal D_j)=0\qquad(a'>2j).
\end{equation}

Next we show that \(\mathcal S_j\to\mathcal D_j\) is an isomorphism on stalks away from a
closed subset of small dimension. Here the stalks have to be taken at all points of the
Nisnevich site, not only at the points of \(T\). These are the pairs \((V,v)\) consisting
of an \'etale \(T\)-scheme \(V\) and a point \(v\in V\), and the stalk of a sheaf
\(\mathcal F\) at \((V,v)\) is \(\mathcal F(\mathcal O^h_{V,v})\). The residue field of
\(v\) can be a nontrivial finite extension of that of its image in \(T\), and then this
stalk is not determined by the stalk at the image.

Let \((V,v)\) be such a pair and put \(s=\dim\overline{\{v\}}\), the dimension of the
closure of \(v\) in \(V\). It equals the dimension of the closure in \(T\) of the image
\(y\) of \(v\), because \(\kappa(v)\) is finite over \(\kappa(y)\). Assume \(s>m\). We
first lift \(V\) to \(Y\). After shrinking \(V\) around \(v\), the map \(V\to T\) is
standard \'etale over an affine open subset of \(T\). Lifting its presentation to an
affine open subset of \(Y\) and inverting the Jacobian, as in the proof of
Lemma~\ref{lem:field}, gives an \'etale map \(Y'\to Y\) with \(Y'\times_YT\cong V\). The
scheme \(Y'\) is regular, the preimages \(V_I\subset V\) of the \(T_I\) are regular, and
by the dimension formula \(\dim\mathcal O_{Y',v}=\dim\mathcal O_{Y,y}=N-s<d\). The
functors and fundamental classes used to construct \(\mathcal S_j\to\mathcal D_j\) are
compatible with \'etale base change, so the restriction of this map to \(V\) is the map
constructed in the same way from \(Y'\) and \(V\).

For every \(V_I\) containing \(v\), the immersion of \(V_I\) into \(Y'\) is, locally at
\(v\), a regular closed pair whose ambient local ring has dimension less than \(d\). It is
pure for \(H\) by the induction hypothesis. To see what this gives for our map, consider
the two factorizations of \(V_I\to P\), through \(Y'\) and through \(w\). Since
fundamental classes are compatible with composition, the two factorizations give the same
fundamental class of \(V_I\to P\), and the one through \(w\) is pure by the arguments of
the preceding paragraphs. On the local scheme at \(v\), purity for \(V_I\to Y'\) therefore
identifies the two terms of the comparison on sections with support in \(V_I\).
Apply this argument to each pointed \'etale neighborhood of \(v\). Continuity at their
inverse limit gives the comparison on the henselian stalk at \((V,v)\). Finally, the map
\(\mathcal S_j\to\mathcal D_j\) is compatible with the Mayer--Vietoris filtrations of both
sides, so it is an isomorphism on the stalk at \((V,v)\) for the whole union. Note that
this step only uses the induction hypothesis in dimensions less than \(d\), although
\(Y\) itself has dimension \(d+m\).

Let \(K=\cofib(\tau_{\le j+1}\mathcal S_j\to\mathcal D_j)\). Since \(\mathcal D_j\) is
concentrated in degree \(j+1\), the cohomology sheaves of \(K\) vanish in degrees above
\(j+1\). At a pair \((V,v)\) with \(\dim\overline{\{v\}}>m\), the stalk of
\(\mathcal S_j\) is isomorphic to that of \(\mathcal D_j\), hence concentrated in degree
\(j+1\) and unchanged by the truncation, so the stalk of \(K\) vanishes.

We claim the following. Let \(\mathcal F\) be a sheaf on \(T_{\Nis}\) such that
\(\mathcal F(\mathcal O^h_{V,v})=0\) for every \'etale \(T\)-scheme \(V\) and every point
\(v\in V\) with \(\dim\overline{\{v\}}>m\). Then \(\mathcal F\) has no cohomology in
degrees above \(m\). (Requiring this only for \(V=T\), that is, only at the points of
\(T\), would not be enough.) Take a section of \(\mathcal F\) over a quasi-compact
\'etale \(T\)-scheme \(V\). At a generic point \(v\) of a component of \(V\) of dimension
greater than \(m\), the stalk \(\mathcal F(\mathcal O^h_{V,v})\) vanishes, so the section
is zero on a Nisnevich neighborhood of \(v\), and the lift of the residue field to this
neighborhood extends over a dense open subset of the closure of \(v\). Proceeding by
Noetherian induction on the closed complement, whose points with closure of dimension
greater than \(m\) are again covered by the hypothesis, one finds that the section is
supported on a closed subset of \(V\) of dimension at most \(m\). The closure of the image
of this subset in \(T\) satisfies the same bound, since everything is of finite type over
\(k\). Thus \(\mathcal F\) is the filtered union of subsheaves supported on closed subsets
of dimension at most \(m\). Direct image along a closed immersion is exact, the Nisnevich
cohomological dimension of a Noetherian scheme is at most its dimension, and cohomology
on the coherent site \(T_{\Nis}\) commutes with filtered colimits. This proves the claim.

Applying the claim to the cohomology sheaves of \(K\), which lie in degrees
\(\le j+1\), gives \(\mathbb H^{a'-1}(T,K)=0\) for \(a'-1>j+1+m\), that is, for
\(a'>j+m+2\). (The hypercohomology spectral sequence converges because \(T\) has finite
Nisnevich cohomological dimension.) Together with \eqref{eq:dual-bound}, the long exact
sequence of \(\tau_{\le j+1}\mathcal S_j\to\mathcal D_j\to K\) proves
\[
       \mathbb H^{a'}(T,\tau_{\le j+1}\mathcal S_j)=0
              \qquad\bigl(a'>\max(2j,j+m+2)\bigr).
\]

By \eqref{eq:image}, \(h^*\alpha=0\), and Lemma~\ref{lem:trace} gives \(\alpha=0\).
\end{proof}

\subsubsection{Deformation to the normal cone at a closed point}\label{sec:deformation}

\begin{lemma}\label{lem:deformation}
Let \(W\) be as in Subsection~\ref{sec:criterion}, with \(\dim W=d\).
If \(H^a(C_{w/W}(j))\ne0\), then for each \(m\ge0\) there is a regular local
\(S\)-scheme \(W_m\), flat and essentially of finite type, of dimension \(d+m\), whose
closed point, again denoted \(w\), has residue field \(\kappa(w)\), such that
\(H^{a+m}(C_{w/W_m}(j))\ne0\).
\end{lemma}
\begin{proof}
It suffices to construct \(W_1\); the general case follows by iteration. We use the deformation to the normal cone of \(w\) in \(W\).
Write \(i:w\hookrightarrow W\), and let \(\rho:\mathcal D=\Spec R[t,\mathfrak m_R/t]\to W\)
be the deformation space; here \(R[t,\mathfrak m_R/t]\) is the subring of
\(R[t,t^{-1}]\) generated by \(R[t]\) and the elements \(x/t\) with
\(x\in\mathfrak m_R\). Let \(\Gm\) act on \(\mathcal D\) with weight \(-1\) on \(t\) and
weight \(+1\) on the elements \(x/t\). The fixed locus is a copy of \(w\). The repeller is
the closed subscheme \(I:w\times\A^1\hookrightarrow\mathcal D\) defined by the vanishing of
the elements \(x/t\), and the attractor is the fiber \(t=0\), which is the normal space
\(N_{w/W}\). They meet in the fixed point \(o=I\sigma\), where \(\sigma\) is the zero
section of the projection \(e:w\times\A^1\to w\).
Let \(E=H_W\) and \(L=I^\triangle(\rho^*E)\). We compute \(L\), and then
\(o^\triangle(\rho^*E)\).

Let \(\iota_N:N_{w/W}\hookrightarrow\mathcal D\) be the inclusion of the fiber \(t=0\) and
\(s_0:w\to N_{w/W}\) its zero section. The fiber product
\((w\times\A^1)\times_{\mathcal D}N_{w/W}\) of the repeller and the attractor is \(w\).
Braden's hyperbolic localization theorem, in the motivic form due to Pham
\cite[Def.~2.8 and Lem.~2.23]{Pham}, says that the base change morphism
\[
                 \sigma^* I^!\rho^*E\longrightarrow s_0^!\iota_N^*\rho^*E
\]
is an equivalence. Its hypotheses hold here. The base \(W\) is Noetherian of finite
dimension. The action is linearizable: for a regular system of parameters
\(x_1,\dots,x_d\) of \(R\), the functions \(t,x_1/t,\ldots,x_d/t\) define an equivariant
closed embedding of \(\mathcal D\) in an affine space over \(W\) with diagonal action. And
\(\rho^*E\) is equivariant, because \(\Gm\) acts trivially on \(W\).

The equations \(x_i/t\) of \(I\) form a regular sequence, and on the fiber \(t=0\) they
restrict to linear coordinates of \(N_{w/W}\). So the square formed by \(I\),
\(\iota_N\), \(\sigma\) and \(s_0\) is transverse. Since fundamental classes are
compatible with transverse base change, the above equivalence carries
\(\sigma^*\pur_I\) to the purity map of the zero section \(s_0\) of the vector bundle
\(N_{w/W}\), which is an equivalence. Thus \(\sigma^*L=0\). Over the open subscheme
\(v:w\times\Gm\hookrightarrow w\times\A^1\), smooth base change gives
\(v^*L=v^*e^*(i^\triangle E)\). The localization triangle for \(\sigma\) and \(v\) now
gives \(L=v_!v^*e^*(i^\triangle E)\).

Next we pass from \(I\) to the point \(o\). The source of \(\pur_I\) is pulled back from
\(w\) along \(e\), since the normal bundle of \(I\) is \(e^*N_{w/W}\), and the zero
section \(\sigma\) is pure for objects pulled back along \(e\). Since fundamental classes
are compatible with the composition \(o=I\sigma\), this gives
\(o^\triangle(\rho^*E)=\sigma^!L\). To compute \(\sigma^!L\), apply \(\sigma^!\) to the
localization triangle of \(e^*(i^\triangle E)\) for \(\sigma\) and \(v\).
This identifies \(\sigma^!L\) with the fiber of multiplication by the Euler class of the
trivial line bundle, \(\susp^{-2,-1}(i^\triangle E)\to i^\triangle E\). The trivial line
bundle has a nowhere vanishing section, so this map is null-homotopic
\cite[Cor.~4.2.3]{DJK}, and the fiber splits:
\begin{equation}\label{eq:split}
 o^\triangle(\rho^*E)\simeq (i^\triangle E)(-1)[-2]\ \oplus\ (i^\triangle E)[-1].
\end{equation}
Finally, let \(W_1\) be the local scheme of \(\mathcal D\) at \(o\). It is regular of
dimension \(d+1\), since \(t\) is a nonzero divisor and the quotient by \(t\) is regular of
dimension \(d\). Its residue field is \(k\), and it is flat and essentially of finite type
over \(S\). Base change along the localization identifies the purity map of \(o\) in
\(\mathcal D\) with that of the closed point of \(W_1\). The second summand in
\eqref{eq:split} therefore gives an injection
\(H^a(C_{w/W}(j))\hookrightarrow H^{a+1}(C_{w/W_1}(j))\). Iterating proves the lemma.
\end{proof}

\subsubsection{Conclusion of the second proof}
We combine the two results. Let \(W\) be as in Subsection~\ref{sec:criterion}, with
\(d=\dim W\ge2\). Let \(j\ge0\) and \(a-j\ge3\), and suppose \(H^a(C_{w/W}(j))\ne0\).
Choose \(m\) with \(N=d+m>j\) and \(a+m>2j\). Lemma~\ref{lem:deformation} gives a regular
local scheme \(W_m\) of dimension \(N\) with \(H^{a'}(C_{w/W_m}(j))\ne0\), where
\(a'=a+m\). On \(W_m\) the source of the Gysin map in \eqref{eq:defect} has weight
\(j-N<0\) and so vanishes. Hence \(C_{w/W_m}(j)=R\Gamma_w(W_m,\F_p(j))\) and
\(H^{a',j}_w(W_m;\F_p)\ne0\). But \(a'>2j\) and \(a'>j+m+2\), so this contradicts
Proposition~\ref{prop:snc}. Hence \(H^a(C_{w/W}(j))=0\) for \(a-j\ge3\).

For \(a\le j\) we argue directly. The target of the Gysin map in \eqref{eq:defect} has no
cohomology in degrees \(\le j\) by Lemma~\ref{lem:low}, and it vanishes altogether if
\(j<0\). If \(j\ge d\), the source is
concentrated in degree \(j+d\), so it contributes to the cohomology of the cofiber only in
degree \(j+d-1>j\). If \(j<d\), the source is zero. Thus, for all \(j\),
\begin{equation}\label{eq:rows}
 H^a(C_{w/W}(j))=0\quad\text{unless }a-j\in\{1,2\}
 \qquad(d\ge2).
\end{equation}
The same holds for each \(\Spec R'\) of Lemma~\ref{lem:field}.
Proposition~\ref{prop:criterion} now gives Theorem~\ref{thm:point} in dimension \(d\), and
the argument of Corollary~\ref{cor:pairs} then gives purity for pairs, which completes the
induction.

\section*{Acknowledgment}
OpenAI Codex assisted with the development of the
arguments, the preparation of the text, and the typesetting.

\end{document}